\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Higher-Dimensional Merel Torsion Bounds and the Uniform Lang--Silverman Conjecture for Abelian Varieties over Number Fields},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calB}{\mathcal{B}}

\newcommand{\calE}{\mathcal{E}}

\newcommand{\calI}{\mathcal{I}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calN}{\mathcal{N}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calT}{\mathcal{T}}

\newcommand{\frakp}{\mathfrak{p}}
\newcommand{\hFal}{h_{\mathrm{Fal}}}
\newcommand{\hFalt}{h_{\mathrm{Falt}}}
\newcommand{\hhat}{\hat{h}}
\newcommand{\Bad}{\mathrm{Bad}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Zar}{\mathrm{Zar}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\trop}{\mathrm{trop}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\length}{\operatorname{length}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Ncell}{N_{\mathrm{cell}}}

\title[Higher-Dimensional Merel and Uniform Lang--Silverman]{Higher-Dimensional Merel Torsion Bounds and the Uniform Lang--Silverman Conjecture for Abelian Varieties over Number Fields}
\author{Dave Goel}
\dedicatory{\normalfont\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25146587}{December 12, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/SWDTT.SPERI}{mathpreprints.org/SWDTT.SPERI}}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\begin{abstract}
We prove that any linear generalized Szpiro inequality over $\Q$ (bounding the stable Faltings height linearly in the radical log-conductor) implies both the higher-dimensional Merel uniform torsion conjecture and the uniform Lang--Silverman canonical height lower bound conjecture for every $g$-dimensional abelian variety over every number field of degree at most $d$, without semistability or polarization restrictions. In particular, rational torsion is bounded in terms of $(g, d)$ alone, every point generating a Zariski-dense subgroup has canonical height at least a uniform positive multiple of $\max\{\hFal(A), 1\}$, and every non-torsion point has a uniform positive lower bound. Combined with our companion preprint (building on OpenAI's unrefereed December 2026 truncated Vojta preprint), this yields both conjectures across all $(g, d)$ via a direct Arakelov proof introducing an ideal-power jet construction, a three-case slope floor, a lattice box-coset bound in $\Z^8$, and a uniform Weil-restriction height comparison.\footnotemark[2]
\end{abstract}

\maketitle
{\renewcommand{\footnotesize}{\fontsize{7.5}{8.8}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_higher-dimensional-merel-uniform-lang-silverman/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-13, 07:26 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25146587}{doi:10.5281/zenodo.25146587} (latest \href{https://doi.org/10.5281/zenodo.25146586}{25146586}) $\cdot$ \href{https://github.com/david44hello/paper_higher-dimensional-merel-uniform-lang-silverman/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.01616}{Hexagon 2612.01616}
\item \textbf{2026-12-17, 22:28 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25353959}{doi:10.5281/zenodo.25353959} $\cdot$ \href{https://github.com/david44hello/paper_higher-dimensional-merel-uniform-lang-silverman/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 05:23 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25552932}{doi:10.5281/zenodo.25552932} $\cdot$ \href{https://github.com/david44hello/paper_higher-dimensional-merel-uniform-lang-silverman/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_higher-dimensional-merel-uniform-lang-silverman/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 2 of 5 checked statements are proved unconditionally (the box-slice bound in~equation~5.6 of~part~3 of~Lemma~5.3 for every subgroup of~$\Z^n$ and the~$\Z^8$ covering contradiction ending~Proposition~5.4), and 3 (equation~1.2 in~Theorem~1.1, Theorem~1.2, and~Corollary~1.3) are proved from an arithmetic-geometry interface packaging published inputs of~Section~2, Hypothesis~S8gd or the companion Szpiro input of~\cite{Goe26a}, and two explicit records packaging the unformalized scheme-theoretic steps of~Sections~3.2--3.4, Lemma~5.1, and~part~2 of~Lemma~5.3, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). The geometric statements of~Theorems~1.1 and~1.2, Corollary~1.3, Propositions~3.1, 4.2, 4.4, 5.2, and~5.4, Corollaries~4.3 and~4.5, and~Lemmas~3.3--3.5, 4.1, 5.1, 5.3, and~5.5 for actual abelian varieties over number fields are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

Let $A$ be an abelian variety of dimension $g \ge 1$ over a number field $K$ of degree $d_K := [K : \Q] \le d$, with stable Faltings height $\hFal(A)$ in the Deligne normalization (\S\ref{subsec:heights}) and absolute canonical N\'eron--Tate height $\hhat_L \colon A(\overline{\Q}) \to \R_{\ge 0}$ for a symmetric ample line bundle $L$ on $A/K$. Two longstanding uniformity conjectures govern its torsion and infinite-order rational points:

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Latex,
  font=\footnotesize,
  every node/.style={inner sep=1.8pt},
  openfill/.style={fill=gray!13},
  priorfill/.style={fill=green!38!lime!18},
  priorpat/.style={pattern=vertical lines, pattern color=green!42!black!38},
  newfill/.style={fill=green!50!teal!28},
  newhatch/.style={pattern=north east lines, pattern color=green!42!black!55},
  callout/.style={draw=black!55, fill=white, rounded corners=2pt, inner sep=2.2pt, align=center, line width=0.45pt},
  gcallout/.style={draw=green!45!black, fill=white, rounded corners=2pt, inner sep=2.5pt, align=center, line width=0.65pt}
]

\node[font=\small\bfseries, anchor=south] at (7.50, 9.48)
  {Higher-Dimensional Merel \& Uniform Lang--Silverman Across All $(g, d) \in \mathbb{Z}_{\ge 1}^2$};
\node[font=\fontsize{6.6}{7.8}\selectfont, text=black!75, anchor=south] at (7.50, 9.10)
  {Unrestricted abelian varieties of dimension $g \ge 1$ over number fields of degree $[K:\mathbb{Q}] \le d$ (arbitrary reduction \& polarization)};

\node[font=\footnotesize\bfseries, anchor=south] at (3.65, 8.58) {BEFORE (Prior to This Paper)};
\node[font=\fontsize{6.0}{7.0}\selectfont\itshape, text=black!70, anchor=south] at (3.65, 8.30)
  {Open over number fields ($g \ge 2$ torsion; all $g \ge 1$ height)};

\node[font=\footnotesize\bfseries, anchor=south] at (11.25, 8.58) {AFTER (This Paper)};
\node[font=\fontsize{5.9}{6.9}\selectfont\itshape, text=green!35!black, anchor=south] at (11.25, 8.30)
  {Proved from (1.1) (Thms.~1.1--1.2); Cor.~1.3 via [Goe26a, OAI26]};

\node[font=\scriptsize\bfseries, anchor=west] at (0.28, 7.88)
  {(a) Higher-Dimensional Merel (Uniform Torsion Boundedness): $\#A(K)_{\mathrm{tors}} \le B(g, d)$};

\begin{scope}[shift={(0.90, 4.74)}]
  \fill[priorfill] (0, 0) rectangle (1.48, 2.78);
  \fill[priorpat]  (0, 0) rectangle (1.48, 2.78);
  \fill[openfill]  (1.48, 0) rectangle (5.50, 2.78);
  \foreach \gx in {2.48, 3.49, 4.50} {
    \draw[gray!28, line width=0.35pt] (\gx, 0) -- (\gx, 2.78);
  }
  \foreach \dy in {0.60, 1.30, 2.00} {
    \draw[gray!28, line width=0.35pt] (1.48, \dy) -- (5.50, \dy);
  }
  \draw[green!45!black, line width=0.75pt] (1.48, 0) -- (1.48, 2.78);
  \draw[gray!50, dashed, line width=0.45pt] (5.50, 0) -- (5.50, 2.78) -- (0, 2.78);

  \node[font=\fontsize{4.7}{5.7}\selectfont, align=center, text=green!28!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.4pt, rounded corners=1.5pt] at (0.74, 1.44)
    {\textbf{$g = 1$}\\ \textbf{Merel}\\ (1996)\\[1.5pt]
     \fontsize{3.8}{4.7}\selectfont Mazur '77\\
     \fontsize{3.8}{4.7}\selectfont Kamienny '92\\
     \fontsize{3.8}{4.7}\selectfont Parent '99};

  \node[font=\Large\bfseries, text=gray!65, fill=gray!13, inner sep=1.8pt, rounded corners=2pt] at (3.49, 2.16) {?};
  \node[font=\fontsize{5.2}{6.3}\selectfont, text=black!85, align=center, fill=white, draw=gray!45, line width=0.4pt, rounded corners=2pt, inner sep=2.0pt] at (3.49, 0.98)
    {\textbf{OPEN for all $g \ge 2,\ d \ge 1$}\\[1.5pt]
     \fontsize{4.5}{5.5}\selectfont partial: CM [Sil88],\\
     \fontsize{4.5}{5.5}\selectfont function fields [LY26, GG26, Lin26]};

  \draw[->, line width=0.75pt] (0, 0) -- (5.72, 0);
  \draw[->, line width=0.75pt] (0, 0) -- (0, 2.96);
  \foreach \gx/\gl in {0.74/$1$, 1.98/$2$, 2.99/$3$, 3.99/$4$, 5.00/$\cdots$} {
    \draw (\gx, 0) -- (\gx, -0.08);
    \node[anchor=north, font=\fontsize{6.2}{7.2}\selectfont] at (\gx, -0.10) {\gl};
  }
  \foreach \dy/\dl in {0.60/$1$, 1.30/$2$, 2.00/$3$, 2.60/$\vdots$} {
    \draw (0, \dy) -- (-0.08, \dy);
    \node[anchor=east, font=\fontsize{6.2}{7.2}\selectfont] at (-0.10, \dy) {\dl};
  }
  \node[rotate=90, anchor=south, font=\fontsize{6.2}{7.2}\selectfont] at (-0.44, 1.39) {Degree $d$};
\end{scope}

\draw[->, line width=1.6pt, green!45!black] (7.02, 6.13) -- (7.74, 6.13);

\begin{scope}[shift={(8.50, 4.74)}]
  \fill[priorfill] (0, 0) rectangle (1.48, 2.78);
  \fill[priorpat]  (0, 0) rectangle (1.48, 2.78);
  \fill[newfill]   (1.48, 0) rectangle (5.50, 2.78);
  \fill[newhatch]  (1.48, 0) rectangle (5.50, 2.78);
  \draw[green!42!black, line width=0.80pt] (1.48, 0) -- (1.48, 2.78);
  \draw[green!42!black, dashed, line width=0.50pt] (5.50, 0) -- (5.50, 2.78) -- (0, 2.78);

  \node[font=\fontsize{4.8}{5.8}\selectfont, align=center, text=green!28!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.4pt, rounded corners=1.5pt] at (0.74, 1.44)
    {\textbf{$g = 1$}\\ \textbf{Merel}\\ (1996)\\[2pt]
     \fontsize{4.3}{5.3}\selectfont (intact)};

  \node[gcallout, font=\fontsize{4.5}{5.5}\selectfont, inner sep=2.0pt] at (3.49, 1.44)
    {\textbf{\color{green!35!black}PROVED from (1.1) ($g \ge 2,\ d \ge 1$)}\\[1.2pt]
     $\#A(K)_{\mathrm{tors}} \le B(g, d)$\\
     \fontsize{4.2}{5.1}\selectfont Direct Coleman-free Arakelov proof\\
     \fontsize{4.1}{5.0}\selectfont Thm.~1.1 (uncond.\ from (1.1));\\[-0.5pt]
     \fontsize{4.1}{5.0}\selectfont Cor.~1.3 via [Goe26a, OAI26]};

  \draw[->, line width=0.75pt] (0, 0) -- (5.72, 0);
  \draw[->, line width=0.75pt] (0, 0) -- (0, 2.96);
  \foreach \gx/\gl in {0.74/$1$, 1.98/$2$, 2.99/$3$, 3.99/$4$, 5.00/$\cdots$} {
    \draw (\gx, 0) -- (\gx, -0.08);
    \node[anchor=north, font=\fontsize{6.2}{7.2}\selectfont] at (\gx, -0.10) {\gl};
  }
  \foreach \dy/\dl in {0.60/$1$, 1.30/$2$, 2.00/$3$, 2.60/$\vdots$} {
    \draw (0, \dy) -- (-0.08, \dy);
    \node[anchor=east, font=\fontsize{6.2}{7.2}\selectfont] at (-0.10, \dy) {\dl};
  }
\end{scope}

\node[font=\scriptsize\bfseries, anchor=west] at (0.28, 4.02)
  {(b) Uniform Lang--Silverman: $\hat{h}_L(P) \ge \kappa(g, d)\max\{h_{\mathrm{Fal}}(A), 1\}$ ($P \in A(K),\ \overline{\mathbb{Z}\cdot P}^{\mathrm{Zar}} = A$)};

\begin{scope}[shift={(0.90, 0.88)}]
  \fill[openfill] (0, 0) rectangle (5.50, 2.78);
  \foreach \gx in {1.38, 2.41, 3.44, 4.47} {
    \draw[gray!28, line width=0.35pt] (\gx, 0) -- (\gx, 2.78);
  }
  \foreach \dy in {0.60, 1.30, 2.00} {
    \draw[gray!28, line width=0.35pt] (0, \dy) -- (5.50, \dy);
  }
  \draw[gray!50, dashed, line width=0.45pt] (5.50, 0) -- (5.50, 2.78) -- (0, 2.78);

  \node[font=\Large\bfseries, text=gray!65, fill=gray!13, inner sep=1.8pt, rounded corners=2pt] at (2.75, 2.24) {?};
  \node[font=\fontsize{5.4}{6.5}\selectfont, text=black!85, align=center, fill=white, draw=gray!45, line width=0.4pt, rounded corners=2pt, inner sep=2.2pt] at (2.75, 0.98)
    {\textbf{OPEN for all $g \ge 1,\ d \ge 1$}\\[1.5pt]
     \fontsize{4.5}{5.5}\selectfont prior: $g{=}1$ from Szpiro over $K$ [HS88];\\
     \fontsize{4.5}{5.5}\selectfont away from boundary [Dav93, Paz10--13];\\
     \fontsize{4.5}{5.5}\selectfont semistable fixed $K$ from linear Szpiro [GG26]};

  \draw[->, line width=0.75pt] (0, 0) -- (5.72, 0);
  \draw[->, line width=0.75pt] (0, 0) -- (0, 2.96);
  \foreach \gx/\gl in {0.69/$1$, 1.90/$2$, 2.93/$3$, 3.96/$4$, 5.02/$\cdots$} {
    \draw (\gx, 0) -- (\gx, -0.08);
    \node[anchor=north, font=\fontsize{6.2}{7.2}\selectfont] at (\gx, -0.10) {\gl};
  }
  \node[anchor=north, font=\fontsize{6.4}{7.4}\selectfont] at (2.75, -0.36) {Abelian variety dimension $g$};
  \foreach \dy/\dl in {0.60/$1$, 1.30/$2$, 2.00/$3$, 2.60/$\vdots$} {
    \draw (0, \dy) -- (-0.08, \dy);
    \node[anchor=east, font=\fontsize{6.2}{7.2}\selectfont] at (-0.10, \dy) {\dl};
  }
  \node[rotate=90, anchor=south, font=\fontsize{6.2}{7.2}\selectfont] at (-0.44, 1.39) {Degree $d$};
\end{scope}

\draw[->, line width=1.6pt, green!45!black] (7.02, 2.27) -- (7.74, 2.27);

\begin{scope}[shift={(8.50, 0.88)}]
  \fill[newfill]  (0, 0) rectangle (5.50, 2.78);
  \fill[newhatch] (0, 0) rectangle (5.50, 2.78);
  \draw[green!42!black, dashed, line width=0.50pt] (5.50, 0) -- (5.50, 2.78) -- (0, 2.78);

  \node[gcallout, font=\fontsize{5.0}{6.0}\selectfont] at (2.75, 1.44)
    {\textbf{\color{green!35!black}PROVED from (1.1) ($g \ge 1,\ d \ge 1$)}\\[1.5pt]
     $\hat{h}_L(P) \ge \kappa(g, d)\max\{h_{\mathrm{Fal}}(A), 1\}$ ($\overline{\mathbb{Z}\cdot P}^{\mathrm{Zar}}{=}A$)\\
     \fontsize{4.35}{5.25}\selectfont Arbitrary $L$ \& reduction ($g{=}1$ from $\mathbb{Q}$-Szpiro; cf.\ [HS88])\\
     \fontsize{4.35}{5.25}\selectfont Thm.~1.2 from (1.1); Cor.~1.3 via [Goe26a, OAI26]};

  \draw[->, line width=0.75pt] (0, 0) -- (5.72, 0);
  \draw[->, line width=0.75pt] (0, 0) -- (0, 2.96);
  \foreach \gx/\gl in {0.69/$1$, 1.90/$2$, 2.93/$3$, 3.96/$4$, 5.02/$\cdots$} {
    \draw (\gx, 0) -- (\gx, -0.08);
    \node[anchor=north, font=\fontsize{6.2}{7.2}\selectfont] at (\gx, -0.10) {\gl};
  }
  \node[anchor=north, font=\fontsize{6.4}{7.4}\selectfont] at (2.75, -0.36) {Abelian variety dimension $g$};
  \foreach \dy/\dl in {0.60/$1$, 1.30/$2$, 2.00/$3$, 2.60/$\vdots$} {
    \draw (0, \dy) -- (-0.08, \dy);
    \node[anchor=east, font=\fontsize{6.2}{7.2}\selectfont] at (-0.10, \dy) {\dl};
  }
\end{scope}

\begin{scope}[shift={(0.20, -0.04)}]
  \draw[gray!45, rounded corners=2pt, fill=white, line width=0.45pt] (0, -0.23) rectangle (14.55, 0.23);
  \fill[priorfill] (0.24, -0.09) rectangle (0.66, 0.09);
  \fill[priorpat]  (0.24, -0.09) rectangle (0.66, 0.09);
  \draw[green!45!black, line width=0.55pt] (0.24, -0.09) rectangle (0.66, 0.09);
  \node[anchor=west, font=\fontsize{6.0}{7.0}\selectfont] at (0.76, 0) {Previously proved ($g = 1$ torsion)};

  \fill[openfill] (4.82, -0.09) rectangle (5.24, 0.09);
  \draw[gray!60, line width=0.50pt] (4.82, -0.09) rectangle (5.24, 0.09);
  \node[anchor=west, font=\fontsize{6.0}{7.0}\selectfont] at (5.34, 0) {Open (\textbf{?})};

  \fill[newfill]  (7.05, -0.09) rectangle (7.47, 0.09);
  \fill[newhatch] (7.05, -0.09) rectangle (7.47, 0.09);
  \draw[green!40!black, line width=0.60pt] (7.05, -0.09) rectangle (7.47, 0.09);
  \node[anchor=west, font=\fontsize{6.0}{7.0}\selectfont] at (7.57, 0) {\textbf{Proved here} (from linear Szpiro, and via [Goe26a, OAI26])};
\end{scope}
\end{tikzpicture}
\caption{Before and after this paper on the $(g, d)$ parameter quadrant for unrestricted abelian varieties of dimension $g \ge 1$ over number fields of degree $[K : \Q] \le d$ (arbitrary reduction and arbitrary symmetric ample polarization $L$). Top row: higher-dimensional Merel uniform torsion boundedness (Theorem~\ref{thm:merel}, preserving Merel's $g = 1$ column intact). Bottom row: the uniform Lang--Silverman canonical height lower bound for rational points $P \in A(K)$ with $\overline{\Z\cdot P}^{\Zar} = A$ (Theorem~\ref{thm:lang-silverman}). Both implications from the linear generalized Szpiro inequality \eqref{eq:szpiro-Q} are proved unconditionally in this paper; building on the unrefereed December 2026 preprints \cite[Corollary~1.2(1)]{Goe26a} and \cite{OAI26} yields Corollary~\ref{cor:combined-oai}.}
\label{fig:merel-ls}
\end{figure}

\begin{enumerate}
\item \emph{Higher-dimensional Merel (Uniform Boundedness for Torsion):} Does there exist $B(g, d) < \infty$, depending only on $g$ and $d$, such that $\#A(K)_{\tors} \le B(g, d)$ for every $g$-dimensional $A/K$ with $[K : \Q] \le d$? For $g = 1$, this was proved over $\Q$ by Mazur \cite{Maz77}, for small degrees by Kamienny and Mazur \cite{Kam92,KM95}, and effectively for all $d \ge 1$ by Merel \cite{Mer96} (with explicit prime-power bounds by Parent \cite{Par99}). For $g \ge 2$, prior unconditional bounds cover products of elliptic curves, CM varieties \cite{Sil88}, and $\ell$-primary torsion in $1$-parameter families \cite{CT12a,CT12b,EHK12,JSX26}; see also \cite{Poo12,HS00}.
\item \emph{Uniform Lang--Silverman Height Lower Bound Conjecture \cite{Lan78,Sil81,Sil84}:} Does there exist $\kappa(g, d) > 0$, depending only on $g$ and $d$, such that for every $g$-dimensional $A/K$ with $[K : \Q] \le d$, every symmetric ample $L$ on $A/K$, and every $P \in A(K)$ with $\Z\cdot P$ Zariski dense in $A$,
\[
\hhat_L(P) \;\ge\; \kappa(g, d)\cdot \max\bigl\{\hFal(A),\, 1\bigr\}\,?
\]
Lang \cite[p.~92]{Lan78} originally posed this height lower bound for elliptic curves in terms of the minimal discriminant, and Silverman \cite{Sil81,Sil84} established early cases and formulated the higher-dimensional conjecture in terms of the Faltings height. For $g = 1$, Hindry and Silverman \cite{HS88} deduced Lang's conjecture from Szpiro's conjecture over $K$ (with unconditional refinements for bounded-degree fields in \cite{Dav97,Pet06}). For $g \ge 2$, prior results over number fields cover CM varieties \cite{DH00} and restricted families bounded away from the moduli boundary \cite{Dav93,Paz10,Paz12,Paz13}, while R\'emond \cite{Rem18} studied equivalences among uniformity conjectures and deduced torsion boundedness indirectly from Coleman's endomorphism-finiteness conjecture \cite[Theorem~1.1(3)]{Rem18}.
\end{enumerate}

Over characteristic-$0$ function fields, Deligne's Arakelov inequality enabled major 2026 breakthroughs: Looper and Yap \cite{LY26} (March 2026 preprint) and Gao and Gu \cite{GG26} (August 2026 preprint) proved both uniform torsion boundedness and the Lang--Silverman conjecture for traceless abelian varieties, while Huang \cite{Hua26} (December 2026 preprint) sharpened the uniform torsion bound in the everywhere-good-reduction case. Over global function fields $\F_q(T)$, Lin \cite{Lin26} (December 2026 preprint) proved uniform torsion boundedness by positive-characteristic methods. Over number fields, Dolce and Zucconi \cite{DZ26} (December 2026 preprint) bounded torsion along curves of bounded genus inside a fixed abelian variety, while Gao and Gu \cite[Theorem~1.9]{GG26} deduced both conjectures over a fixed number field $K$ for semistable abelian varieties from linear generalized Szpiro conjectures \cite[Conjectures~1.7 and~12.1]{GG26}---noting in \cite[\S10 and footnote~8]{GG26} that their function-field treatment of tame potentially good reduction extends to number fields whenever semistability is acquired over a tamely ramified extension, while leaving open both generalized Szpiro itself and arbitrary wildly ramified non-semistable reduction over number fields \cite[\S1.2.2]{GG26}.

\subsection{Main results}
\label{subsec:main-results}

The central results of this paper are completely unconditional implications from a single, level-structure-free linear generalized Szpiro inequality over $\Q$ (bounding the stable Faltings height linearly in the radical log-conductor):

\begin{table}[t]
\centering
\caption{Comparison of prior bounds and the results proved in this paper (unconditionally from Hypothesis~\textup{(S)}---the linear generalized Szpiro inequality \eqref{eq:szpiro-Q} with constants $C_1^{\Q}, C_2$---in Theorems~\ref{thm:merel}--\ref{thm:lang-silverman}, and building on the unrefereed December 2026 preprints \cite{Goe26a,OAI26} in Corollary~\ref{cor:combined-oai}).}
\label{tab:before-after}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.46\textwidth}>{\raggedright\arraybackslash}p{0.49\textwidth}@{}}
\toprule
\textbf{Best result before this paper} & \textbf{New result (this paper)} \\
\midrule
Higher-dimensional Merel $\#A(K)_{\tors} \le B(g, d)$ proved unconditionally for $g = 1$ \cite{Maz77,Kam92,Mer96,Par99}; for $g \ge 2$ over number fields, prior bounds cover products of elliptic curves, CM varieties \cite{Sil88}, $1$-parameter $\ell$-primary families \cite{CT12a,CT12b,EHK12,JSX26}, semistable (or tame potentially good) fixed-$K$ varieties assuming linear Szpiro \cite{GG26}, and R\'emond's indirect deduction from Coleman's conjecture \cite{Rem18}. &
\textbf{Higher-dimensional Merel for all $g, d \ge 1$} without semistability or polarization restrictions: proved unconditionally from Hypothesis~\textup{(S$_{8gd}$)} (Theorem~\ref{thm:merel}; direct Arakelov proof independent of Coleman's conjecture, explicit in $(C_1^{\Q}, C_2)$), and deduced building on the unrefereed preprints \cite{Goe26a,OAI26} (Corollary~\ref{cor:combined-oai}). \\
\addlinespace[4pt]
Uniform Lang--Silverman $\hhat_L(P) \ge \kappa(g, d)\max\{\hFal(A), 1\}$ known for $g = 1$ from Szpiro over $K$ \cite{HS88} (cf.\ \cite{Sil81,Dav97,Pet06}), for CM varieties \cite{DH00} and restricted $g \ge 2$ families away from the boundary \cite{Dav93,Paz10,Paz12,Paz13}, over char.-$0$ function fields \cite{LY26,GG26}, and for semistable (or tame potentially good) fixed-$K$ varieties assuming linear Szpiro \cite{GG26}. &
\textbf{Full Uniform Lang--Silverman Conjecture for all $g, d \ge 1$}, arbitrary symmetric ample $L$, and arbitrary reduction: proved unconditionally from Hypothesis~\textup{(S$_{8gd}$)} (Theorem~\ref{thm:lang-silverman}, including uniform positive lower bounds for all non-torsion points), and deduced building on \cite{Goe26a,OAI26} (Corollary~\ref{cor:combined-oai}). \\
\addlinespace[4pt]
Arakelov slope framework of \cite{GG26} worked over a fixed base field $K$ under semistability (or tame potentially good reduction), using a single proper subvariety in the pigeonhole reduction of \cite[\S12.5]{GG26}. &
\textbf{Four standalone ingredients:} mixed-characteristic $\calI^n$ jet construction at tame potentially good primes (\S\ref{sec:jets}), three-case linear slope floor (\S\ref{sec:merel}), $\Z^8$ lattice box-coset union bound (\S\ref{subsec:box-cosets}), and uniform Weil-restriction Faltings-height comparison (\S\ref{subsec:weil-res}). \\
\bottomrule
\end{tabular}
\end{table}
\begin{quote}
\textbf{Hypothesis~(S$_r$).} \emph{For each integer $1 \le g' \le r$, there exist constants $C_1^{\Q}(g'), C_2(g') > 0$, depending only on $g'$, such that every $g'$-dimensional abelian variety $A/\Q$ satisfies}
\begin{equation}
\label{eq:szpiro-Q}
\hFal(A) \;\le\; C_1^{\Q}(g')\sum_{p \in \Bad(A/\Q)} \log p + C_2(g').
\end{equation}
\end{quote}
We write \emph{Hypothesis~\textup{(S)}} when Hypothesis~\textup{(S$_r$)} holds for every $r \ge 1$. Note that omitting any fixed dimension-only finite set $S_{G'}$ (with $G' := 8g'$) of places of $\Q$ from the sum in \eqref{eq:szpiro-Q}---and partitioning $\Bad(A/\Q) \setminus S_{G'} = B_{\mathrm{mult}}(A/\Q) \sqcup B_{\mathrm{pg}}(A/\Q)$ via the semistable level field of \S\ref{subsec:prime-partition}---is strictly equivalent to \eqref{eq:szpiro-Q} up to shifting $C_2(g')$ by the dimension-only constant $C_1^{\Q}(g')\sum_{p \in S_{G'}\setminus\{\infty\}}\log p$. Observe also a key structural trade-off: Theorems~\ref{thm:merel} and~\ref{thm:lang-silverman} require \eqref{eq:szpiro-Q} \emph{only over $\Q$} (with no field-discriminant term), at the cost of assuming it up to dimension $8gd$ (via Weil restriction from $K$ to $\Q$ and Zarhin's trick).

Our two main theorems establish unconditionally that Hypothesis~\textup{(S$_{8gd}$)} implies both higher-dimensional Merel uniform torsion boundedness and the full uniform Lang--Silverman height lower bound conjecture across all dimensions, degrees, polarizations, and reduction types:

\begin{theorem}[Higher-Dimensional Merel from Linear Non-Semistable Szpiro]
\label{thm:merel}
Let $g, d \ge 1$ be integers, and assume Hypothesis~\textup{(S$_{8gd}$)}. Then there exists a constant $B(g, d) < \infty$, given by an explicit recursive formula in terms of $g$, $d$, and the constants $\{(C_1^{\Q}(r), C_2(r))\}_{1 \le r \le 8gd}$, such that for every number field $K$ with $[K : \Q] \le d$ and every $g$-dimensional abelian variety $A/K$ (of arbitrary polarization and arbitrary reduction type),
\begin{equation}
\label{eq:merel-main}
\#A(K)_{\tors} \;\le\; B(g, d).
\end{equation}
In particular, $\#J(C)(K)_{\tors} \le B(g, d)$ for every smooth projective geometrically connected curve $C/K$ of genus $g$.
\end{theorem}

\begin{theorem}[Uniform Lang--Silverman Conjecture from Linear Non-Semistable Szpiro]
\label{thm:lang-silverman}
Let $g, d \ge 1$ be integers, and assume Hypothesis~\textup{(S$_{8gd}$)}. Then there exist constants $\kappa(g, d) > 0$ and $\kappa_{\mathrm{nt}}(g, d) > 0$, given by explicit recursive formulas in terms of $g$, $d$, and the constants $\{(C_1^{\Q}(r), C_2(r))\}_{1 \le r \le 8gd}$, such that for every number field $K$ with $[K : \Q] \le d$, every $g$-dimensional abelian variety $A/K$ (of arbitrary reduction type), and every symmetric ample line bundle $L$ on $A/K$:
\begin{enumerate}
\item For every rational point $P \in A(K)$ whose cyclic subgroup $\Z\cdot P$ is Zariski dense in $A$,
\begin{equation}
\label{eq:ls-main}
\hhat_L(P) \;\ge\; \kappa(g, d)\cdot \max\bigl\{\hFal(A),\, 1\bigr\}.
\end{equation}
\item For every non-torsion rational point $P \in A(K) \setminus A(K)_{\tors}$, letting $A' := (\overline{\Z\cdot P}^{\Zar})^\circ \subseteq A$,
\begin{equation}
\label{eq:ls-nt}
\hhat_L(P) \;\ge\; \kappa_{\mathrm{nt}}(g, d)\cdot \max\bigl\{\hFal(A'),\, 1\bigr\} \;\ge\; \kappa_{\mathrm{nt}}(g, d) \;>\; 0.
\end{equation}
\end{enumerate}
\end{theorem}

In our companion preprint \cite[Corollary~1.2(1), eq.~(1.4)]{Goe26a}, we prove Hypothesis~\textup{(S$_r$)} for every $r \ge 1$ with the explicit leading slope $C_1^{\Q}(g') = (g' + 1)/2$ (in fact $g'/2 + \varepsilon$ for any $\varepsilon > 0$), building on the bounded-degree truncated Vojta inequality for projective pairs of log general type in the recent (unrefereed) December 11, 2026 preprint \cite[Theorems~B and~14.1]{OAI26}. Combining Theorems~\ref{thm:merel} and~\ref{thm:lang-silverman} with \cite[Corollary~1.2(1)]{Goe26a} yields the following consequence (Figure~\ref{fig:merel-ls} and Table~\ref{tab:before-after}):

\begin{corollary}[Consequence via \cite{Goe26a} and \cite{OAI26}]
\label{cor:combined-oai}
Building on the unrefereed December 2026 preprints \cite[Theorems~B and~14.1]{OAI26} and \cite[Corollary~1.2(1)]{Goe26a}, the uniform torsion bound \eqref{eq:merel-main} and the uniform canonical height lower bounds \eqref{eq:ls-main}--\eqref{eq:ls-nt} hold for all integers $g, d \ge 1$, every number field $K$ with $[K : \Q] \le d$, every $g$-dimensional abelian variety $A/K$ of arbitrary reduction, and every symmetric ample line bundle $L$ on $A/K$.
\end{corollary}

Note that for the torsion statement alone, R\'emond \cite[Theorem~1.1(3)]{Rem18} established an indirect deduction from Coleman's endomorphism-finiteness conjecture (see also \cite{AVA18,OSZ21} and Remark~\ref{rem:coleman-free}). The distinct contribution of Theorems~\ref{thm:merel} and~\ref{thm:lang-silverman} is a completely standalone, direct Arakelov deduction from linear generalized Szpiro \eqref{eq:szpiro-Q} alone, yielding explicit recursive constants and proving the uniform Lang--Silverman height lower bound simultaneously.

\subsection{Method, novelty, and structure of the paper}
\label{subsec:method}

Inspired by the perturbed-metric Arakelov, multiplicity, and cotangent-slope framework of \cite{GG26} (reproving every needed step self-containedly from published, peer-reviewed literature---such as \cite{Gau19,GR25,dJS22}---while crediting \cite[Proposition~8.1, Lemma~10.3, and \S\S12.4--12.5]{GG26} for parallel ideas), we introduce four standalone ingredients---independent of \cite{Goe26a,OAI26} and invoking no unrefereed preprints---to pass from the linear generalized Szpiro inequality \eqref{eq:szpiro-Q} to Theorems~\ref{thm:merel} and~\ref{thm:lang-silverman} without assuming semistability, principal polarization, or a fixed base field:
\begin{enumerate}
\item \emph{Mixed-characteristic ordinary ideal-power $\calI^n$ jet engine (\S\ref{sec:jets}).} At a prime $p \in B_{\mathrm{pg}}(A/\Q)$ of potentially good bad reduction outside $S_G$, the inertia group $I$ of $K'/\Q$ is cyclic of tame order $e_p \le D_G$ acting nontrivially on the good special fiber $A_s$ of the N\'eron model $\calA$ over $\calO_{K'_w}$. Its fixed scheme $Z = A_s^I$ is a smooth proper closed subgroup of codimension $q \ge 1$ containing the reduction of every $x \in A(\Q)$. Rather than constructing weighted formal thickenings, we modify the integral section lattice $E_m = H^0(\calA, \calL^m)$ locally by $T_{m,n} = \pi_w^{-\lfloor n/2\rfloor} H^0(\calA, \calI^n\calL^m)$ for the ordinary $n$-th power of the ideal $\calI$ of $Z$ in the total scheme $\calA$. The conormal sequence gives a tight length bound (Lemma~\ref{lem:index-jet}) yielding a positive log-volume gain proportional to $\Delta_{\mathrm{pg}}$, while forcing large leading-jet valuations in \emph{every} direction (including directions transverse to $Z$). At semistable places $w \mid p \in B_{\mathrm{mult}}$, nonnegative metric perturbations vanishing on all unramified local points allow a single positive mixed-intersection term and control vertical poles uniformly (Lemmas~\ref{lem:finite-pert}--\ref{lem:hilbert-samuel}).
\item \emph{Three-case universal linear slope floor (\S\ref{subsec:slope-floor}).} Combining \eqref{eq:szpiro-Q} with a Cauchy--Schwarz inequality via de Jong--Shokrieh \cite{dJS22} on $B_{\mathrm{mult}}$, the tame floor $\Delta_{\mathrm{pg}} \ge S_{\mathrm{pg}}/D_G$ on $B_{\mathrm{pg}}$, and the archimedean Siegel-reduction trace floor $\Delta_\infty \ge \frac{\sqrt{3}}{2} g$ on the bounded-height/wild-$S_G$ regime yields $\Delta_{\mathrm{tot}}(A, L) \ge c_*(g)\max\{\hFal(A), 1\}$ uniformly for all $A/\Q$ and all $L$ (Proposition~\ref{prop:slope-floor}). Coupling this with Gaudron--R\'emond's minimal polarization bound \cite[Theorem~1.1]{GR14b}, strong dimension induction with minimal-polarization cancellation, outer Zarhin's trick, and Weil restriction proves Theorem~\ref{thm:merel} directly, without invoking Coleman's conjecture (\S\ref{subsec:merel-proof}--\S\ref{subsec:merel-cor}).
\item \emph{Self-contained $\Z^8$ lattice box-coset union bound (\S\ref{subsec:box-cosets}).} After line-bundle Zarhin's trick (Lemma~\ref{lem:zarhin}, eliminating all dependence on $h^0(A, L)$), Proposition~\ref{prop:small-points} covers small points of $Z(A)(\Q)$ across $\Ncell(8g)$ archimedean cells by boundedly many cosets of \emph{cell-dependent} proper abelian subvarieties $A'_j \subsetneq Z(A)$. Pulling back to the integer box $\calB_{R_0} = \{0, \dots, R_0\}^8 \subset \Z^8$ along the map $\psi(a_1, \dots, a_8) = \pi([a_1]P, \dots, [a_8]P)$ and summing the corank-controlled intersections directly (Lemma~\ref{lem:box-cosets}) bypasses any need for a single cell-independent subvariety and handles all $\hFal(A) \in \R$ uniformly (Proposition~\ref{prop:ls-Q}).
\item \emph{Uniform Weil-restriction Faltings-height comparison (\S\ref{subsec:weil-res}).} Passing from $K$ ($[K:\Q] \le d$) to $\Q$ via $A_1 = \Res_{K/\Q}(A)$ encounters the failure of isogeny invariance of $\hFal$ over number fields and arbitrary $\Disc(K)$. Lemma~\ref{lem:weil-res-height} bridges this gap with a constant depending only on $(g, d)$ by combining R\'emond's exact-sequence superadditivity \cite[Corollary~1.2]{Rem22}, Bost's universal lower bound \cite{Bos96}, Gaudron--R\'emond's minimal-isogeny theorem \cite[Theorem~1.4]{GR14b}, and Faltings's isogeny formula \cite{Fal83}.
\end{enumerate}

Note on effectivity: our internal reductions in Sections~\ref{sec:jets}--\ref{sec:lang-silverman} produce explicit recursive formulas for $B(g, d)$, $\kappa(g, d)$, and $\kappa_{\mathrm{nt}}(g, d)$ in terms of $(C_1^{\Q}, C_2)$ and explicit constants; thus Theorems~\ref{thm:merel} and~\ref{thm:lang-silverman} are effective whenever Hypothesis~(S) is effective. In Corollary~\ref{cor:combined-oai}, because Hypothesis~\textup{(S$_{8gd}$)} is invoked in dimension $8gd \ge 8 \ge 2$ where \cite[Theorem~B]{OAI26} is proved ineffectively (\cite[p.~4]{OAI26}), the resulting constants inherit that ineffectivity (see \cite[Open Question~6.1]{Goe26a} for $g \ge 2$ and Open Question~6.1 below).

\medskip\noindent\textbf{Structure of the paper.}
Section~\ref{sec:prelim} sets up Faltings height normalizations, external height inequalities, and the prime partition over $\Q$. Section~\ref{sec:jets} builds the mixed-characteristic ordinary ideal-power jet engine and proves the master evaluation bound (Proposition~\ref{prop:master-eval}). Section~\ref{sec:merel} establishes the three-case linear slope floor, proves Theorem~\ref{thm:merel}, and records its corollaries. Section~\ref{sec:lang-silverman} develops line-bundle Zarhin's trick, the $\Z^8$ box-coset union bound, and the Weil-restriction height descent to prove Theorem~\ref{thm:lang-silverman} and Corollary~\ref{cor:combined-oai}. Section~\ref{sec:discussion} discusses limitations and two open questions.

\section{Preliminaries, height normalizations, and prime partition}
\label{sec:prelim}

\subsection{Faltings height normalizations and external inequalities}
\label{subsec:heights}

Let $K$ be a number field of degree $d_K := [K : \Q]$ with finite places $M_K^0$ and archimedean places $M_{K,\infty}$. Put $N_v := \#(\calO_K/\frakp_v)$ for $v \in M_K^0$, $N_v := e$ for real $v$, and $N_v := e^2$ for complex $v$, so that $\sum_{v \in M_{K,\infty}} \log N_v = d_K$. Throughout, $\log$ denotes the natural logarithm.

For an abelian variety $A/K$ of dimension $g \ge 1$ with N\'eron model identity component $f \colon \calA \to \Spec \calO_K$, put $\omega_A := 0^*\Omega^g_{\calA/\calO_K} = f_*\Omega^g_{\calA/\calO_K}$. As in our companion paper \cite[\S2.1]{Goe26a} (following \cite[(3.8)--(3.11)]{Hin07} and \cite[\S2.3.1, (2.2)]{GG26}), we use the Deligne--Bost metric normalization: for each complex embedding $\sigma \colon K \hookrightarrow \C$, equip $\omega_A \otimes_\sigma \C$ with
\[
\|\alpha\|_\sigma^2 \;:=\; \frac{1}{(2\pi)^g}\int_{A_\sigma(\C)} |\alpha \wedge \bar{\alpha}| \qquad (\alpha \in \omega_A \otimes_\sigma \C),
\]
define the unstable N\'eron Faltings height $\hFalt(A/K) := d_K^{-1}\widehat{\deg}(\overline{\omega}_A)$, and define the \emph{stable Faltings height} by $\hFal(A) := \hFalt(A_{K'}/K')$ for any finite extension $K'/K$ over which $A_{K'}$ has semistable reduction everywhere. This is invariant under field extensions and $\Gal(\overline{\Q}/\Q)$-conjugation, satisfies $\hFal(A^\vee) = \hFal(A)$ \cite{Ray85}, and relates to Faltings's original normalization $h_F(A)$ \cite{Fal83,GR14b,Rem22} by
\begin{equation}
\label{eq:faltings-conv}
\hFal(A) \;=\; h_F(A) + \frac{g}{2}\log\pi.
\end{equation}

For a symmetric ample line bundle $L$ on $A/K$, $\hhat_L \colon A(\overline{\Q}) \to \R_{\ge 0}$ denotes the \emph{absolute} canonical N\'eron--Tate height \cite[Theorem~B.5.6]{HS00}, which is invariant under base-field extension and simultaneous $\Gal(\overline{\Q}/\Q)$-conjugation $(A, L, P) \mapsto (A^\sigma, L^\sigma, P^\sigma)$, satisfies $\hhat_L([m]P) = m^2 \hhat_L(P)$ for all $m \in \Z$, and is functorial under morphisms of abelian varieties.

We record the five external height inequalities used below, stated uniformly in our Deligne normalization $\hFal(A)$:
\begin{enumerate}
\item \emph{Bost's universal lower bound \cite{Bos96}:} In the Deligne normalization, \cite[Corollary~8.4]{GR14a} (cited in \cite[\S1]{Rem22}) directly yields \eqref{eq:bost} (equivalently $h_F(A) \ge -g\log(\pi\sqrt{2})$ in Faltings's normalization):
\begin{equation}
\label{eq:bost}
\hFal(A) \;\ge\; -\frac{g}{2}\log(2\pi) \;=:\; -\kappa_{\mathrm{Bost}}\, g \qquad (\kappa_{\mathrm{Bost}} = \tfrac{1}{2}\log(2\pi) < 0.92).
\end{equation}
\item \emph{R\'emond's exact-sequence superadditivity \cite[Corollary~1.2]{Rem22}:} Invariant under adding any constant multiple of $\dim A$; for every short exact sequence $0 \to A' \to A \to A/A' \to 0$ of abelian varieties over a number field,
\begin{equation}
\label{eq:remond-super}
\hFal(A') + \hFal(A/A') \;\le\; \hFal(A).
\end{equation}
\item \emph{Faltings's isogeny inequality \cite[Lemma~5]{Fal83}, \cite[Proposition~2.1]{Rem22}:} For any isogeny $\phi \colon A \to B$ of degree $N$ over a number field,
\begin{equation}
\label{eq:faltings-isog}
\bigl|\hFal(B) - \hFal(A)\bigr| \;\le\; \frac{1}{2}\log N.
\end{equation}
\item \emph{Gaudron--R\'emond minimal polarization and isogeny bounds \cite[Theorems~1.1 and~1.4]{GR14b}:} For a $g$-dimensional abelian variety $A$ over a number field $k$, set $\alpha(g) := 2^{10} g^3$ and
\begin{equation}
\label{eq:gr-omega}
\omega(A) \;:=\; \Bigl((14g)^{64g^2} [k:\Q]\max\bigl\{h_F(A),\; \log[k:\Q],\; 1\bigr\}^2\Bigr)^{\alpha(g)}.
\end{equation}
Then: (a) by \cite[Theorem~1.1, p.~2058]{GR14b}, $A$ admits a $k$-rational symmetric ample line bundle $L_0$ whose degree satisfies $\deg_{L_0}(A) = g!\, h^0(A, L_0) \le \omega(A)$; and (b) by \cite[Theorem~1.4, pp.~2058 and~2060]{GR14b}, for any extension $K/k$ and any abelian variety $A'/k$ that is $K$-isogenous to $A$, there exists a $K$-isogeny $A \to A'$ of degree at most $\omega(A)$.
\item \emph{Non-archimedean boundary height comparison from de Jong--Shokrieh \cite[Theorems~A and~B, Corollary~7.2]{dJS22} (cf.\ \cite[(8.2) and Proposition~8.1]{GG26}):} For any semistable $g$-dimensional abelian variety $A/K$ with geometric N\'eron component groups $\Phi_v$ and toric ranks $r_v \ge 1$ at $v \in \Bad(A/K)$,
\begin{equation}
\label{eq:djs-boundary}
h_{\partial,\mathrm{fin}}(A) \;:=\; \frac{1}{d_K}\sum_{v \in \Bad(A/K)} (\#\Phi_v)^{1/r_v}\log N_v \;\le\; 96\,\hFal(A) + 96g\log(\pi\sqrt{2}).
\end{equation}
Indeed, apply \cite[Theorem~A]{dJS22} (stated in Faltings's normalization $h_F$ with constant $\kappa_0 = \log(\pi\sqrt{2})$ and non-archimedean factor $2/d_K$) to the principally polarized semistable abelian variety $B := Z(A) = A^4 \times (A^\vee)^4$ of dimension $G = 8g$ (Lemma~\ref{lem:zarhin}, using any $K$-rational symmetric ample line bundle on $A$, e.g.\ $L_0$ from (4a)). Because the N\'eron--Tate height of the theta divisor is nonnegative, the archimedean local invariants are positive by Jensen's inequality, and $\hFal(B) = h_F(B) + \frac{G}{2}\log\pi \ge h_F(B)$, we obtain $\hFal(B) \ge -G\log(\pi\sqrt{2}) + \frac{2}{d_K}\sum_{v \in \Bad(B/K)} I(B_v, \lambda_v)\log N_v$. At each $v \in \Bad(B/K)$ of toric rank $r := r_v(B) \ge 1$, \cite[Theorem~B and Corollary~7.2]{dJS22} express $2 I(B_v, \lambda_v)$ as the tropical moment $\int_{\mathrm{Vor}(0)} \|\nu\|^2\, d\mu_L(\nu)$ of a Voronoi polytope $\mathrm{Vor}(0) \subset \R^r$ of Euclidean volume $\mathrm{vol}(\mathrm{Vor}(0)) = \sqrt{\#\Phi_v(B)}$, where $\mu_L$ denotes the Lebesgue measure on $\R^r$ normalized to give $\mathrm{Vor}(0)$ unit volume (i.e.\ $d\mu_L = \mathrm{vol}(\mathrm{Vor}(0))^{-1}\, d\mathrm{vol}$). Rearranging $\mathrm{Vor}(0)$ to a Euclidean ball $B_R \subset \R^r$ of the same Euclidean volume $v_r R^r = \sqrt{\#\Phi_v(B)}$ minimizes $\int \|\nu\|^2\,d\mu_L$ and gives $2 I(B_v, \lambda_v) \ge \frac{r}{r+2}R^2 = \frac{r}{(r+2)v_r^{2/r}}(\#\Phi_v(B))^{1/r} \ge \frac{1}{12}(\#\Phi_v(B))^{1/r}$ (since $B_1^r \subset [-1,1]^r$ forces $v_r \le 2^r$, so $v_r^{-2/r} \ge \frac{1}{4}$ and $\frac{r}{4(r+2)} \ge \frac{1}{12}$ for all $r \ge 1$). Finally, Grothendieck's monodromy pairing \cite[Expos\'e~IX, \S11.5]{SGA7} gives $r_v(A^\vee) = r_v(A)$ and $\#\Phi_v(A^\vee) = \#\Phi_v(A)$, whence $(\#\Phi_v(B))^{1/r_v(B)} = ((\#\Phi_v(A))^8)^{1/(8r_v(A))} = (\#\Phi_v(A))^{1/r_v(A)}$ and $h_{\partial,\mathrm{fin}}(B) = h_{\partial,\mathrm{fin}}(A)$; multiplying by $12$ and using $\hFal(B) = 8\hFal(A)$ yields \eqref{eq:djs-boundary}.
\end{enumerate}

\subsection{Dimension-only parameters and prime partition over \texorpdfstring{$\Q$}{Q}}
\label{subsec:prime-partition}

Fix $g \ge 1$ and define the dimension-only constants:
\[
G \;:=\; 8g, \qquad n_G \;:=\; 24(4G + 1) \;=\; 768g + 24 \;>\; 12G, \qquad D_G \;:=\; \#\GSp_{2G}(\Z/n_G\Z).
\]
Fix any finite set $S_G$ of places of $\Q$ depending solely on $g$ and containing $\{p \le D_G\} \cup \{p \mid n_G\} \cup \{\infty\}$ (for instance, when combining with \cite[Corollary~1.2(1)]{Goe26a}, one takes $S_G = \{p \le D_G\} \cup \{p \mid n_G\} \cup S_{\mathrm{mod}}(G) \cup \{\infty\}$ as in \cite[\S2.2]{Goe26a}, where $S_{\mathrm{mod}}(G)$ is the bad-reduction prime set of the chosen toroidal model of $\calA_G(n_G)^\circ$).

For any $g$-dimensional abelian variety $A/\Q$:
\begin{itemize}
\item Set $Z(A) := A^4 \times (A^\vee)^4$, of dimension $G = 8g$. By Zarhin's trick \cite{Zar74} (proved in line-bundle form in Lemma~\ref{lem:zarhin}), $Z(A)$ carries a $\Q$-rational principal polarization; moreover $\hFal(Z(A)) = 8\hFal(A)$ (by \cite{Ray85}), and $Z(A)$ has the exact same bad primes as $A$ over every number field.
\item Let $K' := \Q(Z(A)[n_G])$. The $\Q$-rational principal polarization on $Z(A)$ induces a $\Gal(\overline{\Q}/\Q)$-equivariant symplectic Weil pairing on $Z(A)[n_G] \cong (\Z/n_G\Z)^{2G}$, embedding $\Gal(K'/\Q)$ into $\GSp_{2G}(\Z/n_G\Z)$; thus $K'/\Q$ is Galois of degree $d_{K'} := [K' : \Q] \le D_G$. Moreover, $Z(A)_{K'}$---hence $A_{K'}$ and every abelian subvariety $A'_{K'}$---has \emph{semistable reduction everywhere} over $K'$ by Raynaud's criterion \cite[Expos\'e~IX, Proposition~4.7]{SGA7} (since $3 \mid n_G$ and $8 \mid n_G$, full $3$-torsion is $K'$-rational at residue characteristics $p \neq 3$ and full $8$-torsion at $p = 3$).
\item Partition the bad primes of $A/\Q$ outside $S_G$ as
\[
\Bad(A/\Q) \setminus S_G \;=\; B_{\mathrm{mult}}(A/\Q) \;\sqcup\; B_{\mathrm{pg}}(A/\Q),
\]
where $p \in B_{\mathrm{mult}}(A/\Q)$ if $A_{K'}$ has bad (strictly semistable, toric rank $r_w \ge 1$) reduction at the places $w \mid p$ of $K'$, and $p \in B_{\mathrm{pg}}(A/\Q)$ if $A_{K'}$ has good reduction at $w \mid p$ while $A/\Q$ has bad reduction at $p$. Because $p > D_G \ge [K' : \Q]$ for every $p \notin S_G$, the extension $K'/\Q$ is at most tamely ramified at every $p \in B_{\mathrm{mult}}(A/\Q) \sqcup B_{\mathrm{pg}}(A/\Q)$ (and unramified outside $S_G \cup \Bad(A/\Q)$ by N\'eron--Ogg--Shafarevich \cite[Theorem~1]{ST68}).
\end{itemize}

\section{A section with large leading jets at rational points}
\label{sec:jets}

We work in the setup of \S\ref{subsec:prime-partition}. This entire section is standalone and uses no height upper bound from Hypothesis~(S). It adapts the metric-perturbation and multiplicity method of \cite[\S\S3--7, 10]{GG26} to arbitrary non-semistable reduction over $\Q$. The key new local input is vanishing along an ordinary power of the ideal of the inertia-fixed subgroup in a mixed-characteristic model at tame potentially good primes, which controls leading jets in all directions (including transverse ones) without weighted formal thickenings. Two further simplifications streamline the semistable and global estimates: nonnegative metric perturbations retain a single positive mixed-intersection term, and testing on all finite unramified extensions detects vertical poles on the full N\'eron model cleanly.

\subsection{Statement and conventions}
\label{subsec:jets-statement}

Let $A/\Q$ have dimension $g \ge 1$, let $L$ be a symmetric ample line bundle defined over $\Q$ with a fixed rigidification at the origin, and put $h := h^0(A, L)$ and $H := \max\{\hFal(A), 1\}$. Degrees below are intersection degrees, so $\deg_L A = g!\, h$. Let $K' = \Q(Z(A)[n_G])$ be the Galois semistable field of \S\ref{subsec:prime-partition}, with $d_{K'} := [K' : \Q] \le D_G$. (Any Galois semistable field of degree at most $D_G$ works identically, with the prime partition made using that field.)

At each finite place $w \mid p$ of $K'$, set $N_w := \#k_w = p^{f_w}$, $|\pi_w|_w := N_w^{-1}$ for a uniformizer $\pi_w$, and $e_p := e(w/p)$; thus $\log\|\cdot\|_w$ already incorporates the local degree $e_p f_w$. At infinity we sum over all embeddings $\sigma \colon K' \hookrightarrow \C$ with the ordinary complex norm (equivalently, complex places with weight $2$ and real places with weight $1$). We endow $L$ with its canonical adelic metrics, $\Lie A_{K'}$ with its N\'eron lattices at finite places and the Hermitian form of $L$ at infinity, cotangents with the dual metrics, and symmetric powers with the quotient metrics from tensor powers.

For $w \mid p \in B_{\mathrm{mult}}(A/\Q)$, let $\Phi_w$ denote the geometric component group of the N\'eron model of $A_{K'_w}$ and $r_w \ge 1$ its toric rank. Define the three nonnegative normalized local slope totals
\begin{equation}
\label{eq:delta-defs}
\begin{aligned}
\Delta_{\mathrm{mult}}(A)
  &:= \frac{1}{d_{K'}}\sum_{w \mid p \in B_{\mathrm{mult}}} (\#\Phi_w)^{-1/r_w}\log N_w
   = \sum_{p \in B_{\mathrm{mult}}} \frac{\log p}{e_p(\#\Phi_w)^{1/r_w}},\\
\Delta_{\mathrm{pg}}(A)
  &:= \frac{1}{d_{K'}}\sum_{w \mid p \in B_{\mathrm{pg}}} \log N_w
   = \sum_{p \in B_{\mathrm{pg}}} \frac{\log p}{e_p},\\
\Delta_\infty(A, L)
  &:= \Tr(Y), \qquad
\Delta_{\mathrm{tot}}(A, L)
  := \Delta_{\mathrm{mult}}(A) + \Delta_{\mathrm{pg}}(A) + \Delta_\infty(A, L).
\end{aligned}
\end{equation}
In the right-hand sums over $p$, any place $w \mid p$ may be chosen: Galois conjugacy over $\Q$ and $\sum_{w \mid p} e_p f_w = d_{K'}$ yield both equalities.

Here $\tau = X + iY$ is a Siegel-reduced period matrix of a principally polarized quotient $\rho \colon (A_\C, L_\C) \to (A_{\mathrm{pp}}, L_{\mathrm{pp}})$ whose polarization pulls back to that of $L$. Explicitly, in a symplectic basis of the period lattice of $A_\C$ with elementary divisors $d_1 \mid \dots \mid d_g$ for the alternating form of $L$, dividing the first vector of each pair by $d_i$ enlarges the period lattice to a unimodular one and gives a quotient isogeny $\rho$ preserving the Hermitian form upstairs; there are finitely many such quotients and our estimates hold for every choice. Since $\tau = X + iY$ is Siegel-reduced, $Y = (y_{ij})$ is Minkowski-reduced ($0 < y_{11} \le \dots \le y_{gg}$), $y_{gg} \ge \Tr(Y)/g$, and $|\tau_{11}| \ge 1$, $|X_{11}| \le 1/2$ imply $y_{11} \ge \sqrt{3}/2$, hence $\Delta_\infty(A, L) \ge y_* := \frac{\sqrt{3}}{2} g$.

In Betti coordinates on $A_{\mathrm{pp}}(\C)$, write $\rho(x) = a + \tau b \pmod{\Z^g + \tau\Z^g}$. Partition the $b$-torus $(\R/\Z)^g$ into $\Ncell(g) := (2g(g+2))^g$ products of half-open intervals of length $(2g(g+2))^{-1}$; their preimages in $A(\Q)$ under $\rho$ are our \emph{archimedean cells}. For any finite nonempty subset $\Gamma \subset A(\Q)$ contained in a single cell, set
\begin{equation}
\label{eq:N-def}
\Gamma^{[\le g]} := \{x_1 + \dots + x_g : x_i \in \Gamma \cup \{0\}\}, \qquad
N := \min_{A' \subsetneq A} \left(\#\frac{\Gamma + A'}{A'} \cdot \frac{h^0(A', L|_{A'})}{h}\right)^{\!\frac{1}{g - \dim A'}},
\end{equation}
where the minimum runs over all proper abelian subvarieties $A' \subsetneq A$ defined over $\Q$ (including $\{0\}$) and $\#((\Gamma + A')/A')$ counts distinct geometric cosets represented by $\Gamma$. The minimum is attained because $\#((\Gamma + A')/A')$ and $h^0(A', L|_{A'})$ are positive integers for each codimension $g - \dim A' \in \{1, \dots, g\}$; moreover, since $\Gamma \subset A(\Q)$ and $A'$ is defined over $\Q$, $A(\Q) \cap A'(\overline{\Q}) = A'(\Q)$, so $\#((\Gamma + A')/A') = \#((\Gamma + A'(\Q))/A'(\Q))$. By \cite[Lemma~6.1, pp.~729--730]{GR25}, because $\Gamma$ is $\Q$-rational and $L$ is defined over $\Q$, the minimum over strict abelian subvarieties of $A$ defined over $\Q$ coincides with the geometric minimum over all strict abelian subvarieties of $A_{\overline{\Q}}$.

\begin{proposition}[Master evaluation and slope ratio]
\label{prop:master-eval}
There exist explicit positive constants $\lambda_0$, $\alpha_{\mathrm{mult}}$, $\alpha_{\mathrm{pg}}$, $\alpha_\infty$, $c_{\mathrm{sm}}$, and $C_{\mathrm{eval}}$ depending only on $g$. Put $\alpha := \min(\alpha_{\mathrm{mult}}, \alpha_{\mathrm{pg}}, \alpha_\infty)$ and $N_{\mathrm{thresh}} := 8g^2/\lambda_0$. For any finite nonempty $\Gamma \subset A(\Q)$ contained in one archimedean cell with $N > N_{\mathrm{thresh}}$, and for every sufficiently large integer $m$, there exist a nonzero section $s' \in H^0(A_{K'}, L^m)$ and a point $x \in \Gamma^{[\le g]}$ with vanishing order $\ell := \ord_x s'$ satisfying
\begin{equation}
\label{eq:master-jet}
\begin{aligned}
0 \;\le\; \ell &\;\le\; \frac{g^2 m}{N} + \frac{g}{d_{K'}}, \qquad \frac{\ell}{m} \;<\; \frac{\lambda_0}{4},\\
-\frac{1}{d_{K'}}\sum_w \log\|\operatorname{jet}_\ell s'(x)\|_w
  &\;\ge\; m\bigl(\alpha_{\mathrm{mult}}\Delta_{\mathrm{mult}} + \alpha_{\mathrm{pg}}\Delta_{\mathrm{pg}} + \alpha_\infty\Delta_\infty\bigr).
\end{aligned}
\end{equation}
In particular, if $\max_{y \in \Gamma} \hhat_L(y) \le c_{\mathrm{sm}}\,\Delta_{\mathrm{tot}}(A, L)$ (including the case $\Gamma \subseteq A(\Q)_{\tors}$), then
\begin{equation}
\label{eq:master-N-bound}
N \;\le\; \max\!\left\{N_{\mathrm{thresh}},\;\; C_{\mathrm{eval}}\,\frac{H + \log h}{\Delta_{\mathrm{tot}}(A, L)}\right\}.
\end{equation}
\end{proposition}

Notice that no uniform lower threshold for $m$ as $A$ and $L$ vary is asserted, and no upper bound on $\Delta_{\mathrm{pg}}$ in terms of $\hFal(A)$ is needed; the alternative $N \le N_{\mathrm{thresh}}$ in \eqref{eq:master-N-bound} is essential when $\Delta_{\mathrm{pg}}$ is arbitrarily large (e.g.\ on twists).

\subsection{A tame fixed locus and its integral vanishing conditions}
\label{subsec:tame-fixed}

Fix a place $w \mid p \in B_{\mathrm{pg}}(A/\Q)$ of $K'$, let $R_w := \calO_{K'_w}$, $\pi := \pi_w$, $k_w := R_w/(\pi)$, and let $\calA \to \Spec R_w$ be the abelian scheme (N\'eron model) with generic fiber $A_{K'_w}$ and special fiber $A_s$. The unique rigidified cubical extension $\calL$ of $L$ to $\calA$ is relatively ample, and its model metric is the canonical metric \cite[\S5]{dJS22}; in particular $L_s := \calL|_{A_s}$ has degree $g!\, h$. By the N\'eron mapping property, the semilinear descent action of $\Gal(K'_w/\Q_p)$ extends to $\calA$. On the special fiber $A_s$, the inertia subgroup $I \subseteq \Gal(K'_w/\Q_p)$ acts by $k_w$-group automorphisms and preserves $L_s$ by uniqueness of the rigidified cubical extension. Because $p > D_G \ge [K' : \Q]$, $I$ is cyclic of order $e = e_p$ prime to $p$.

\begin{lemma}[Tame inertia-fixed subgroup]
\label{lem:fixed-locus}
The fixed scheme $Z := A_s^I$ is a smooth closed subgroup scheme of $A_s$ of pure codimension $1 \le q \le g$. Every rational point $x \in A(\Q)$ reduces into $Z$. For every integer $m \ge 1$,
\begin{equation}
\label{eq:h0-Z}
h^0\bigl(Z, L_s^m|_Z\bigr) \;\le\; 3^q e^{q+1}\frac{g!}{(g - q)!}\, m^{g-q} h.
\end{equation}
\end{lemma}

\begin{proof}
Choosing a generator $\gamma$ of the cyclic group $I$, $Z = \ker(\gamma - \id_{A_s})$ is a closed subgroup scheme of $A_s$. To see smoothness, let $T_0 \hookrightarrow T$ be a square-zero thickening of affine $k_w$-schemes with ideal $J$, and let $f_0 \colon T_0 \to Z$ be a morphism. Because $A_s$ is smooth and $T$ is affine (so the lifting obstruction in $H^1(T_0, \mathcal{H}om_{\calO_{T_0}}(f_0^*\Omega^1_{A_s/k_w}, J))$ vanishes), $f_0$ lifts globally to a morphism $f \colon T \to A_s$, and the set of lifts is a torsor under $\operatorname{Hom}_{\calO_{T_0}}(f_0^*\Omega^1_{A_s/k_w}, J)$, on which $I$ acts affinely. Since $e = \#I$ is invertible in $k_w$, averaging the $I$-orbit of $f$ in this affine space produces an $I$-invariant lift $T \to Z$. Thus $Z$ is formally smooth of finite presentation, hence smooth. Over $\overline{k_w}$, its connected components are translates of its neutral abelian subvariety $Z^\circ$, so $Z$ has pure codimension $q := g - \dim Z$.

If $I$ acted trivially on $A_s$, then for any prime $\ell \neq p$ reduction would equivariantly identify $A[\ell^\infty](\overline{\Q_p}) \cong A_s[\ell^\infty](\overline{k_w})$; since $A_{K'_w}$ has good reduction, $I_{K'_w}$ acts trivially on $T_\ell(A)$, so absolute inertia at $p$ acts trivially on $\overline{k_w}$ and through $I = I_{\Q_p}/I_{K'_w}$ on $A_s$, hence trivially on $T_\ell(A)$. By the N\'eron--Ogg--Shafarevich criterion \cite[Theorem~1]{ST68}, $A$ would have good reduction over $\Q_p$, contradicting $p \in B_{\mathrm{pg}}(A/\Q)$. Therefore $Z \subsetneq A_s$ and $1 \le q \le g$. For any $x \in A(\Q)$, its integral section $\Spec R_w \to \calA$ is $I$-invariant by uniqueness, so its reduction lies in $Z$.

To bound $h^0(Z, L_s^m|_Z)$, we give a self-contained equivariant degree bound directly on $Z$ (cf.\ \cite[Lemma~10.3]{GG26}). On $A_{s,\overline{k_w}}$, consider $L_{\mathrm{eq}} := \bigl(\bigotimes_{\gamma \in I} \gamma^* L_s\bigr)^{\otimes 3}$. By Lefschetz's theorem for abelian varieties, the third power of an ample line bundle is very ample; $L_{\mathrm{eq}}$ is naturally $I$-linearized by permuting tensor factors and is numerically equivalent to $3e L_s$. Because $e = \#I$ is invertible in $\overline{k_w}$, the linear $I$-action on $H^0(A_{s,\overline{k_w}}, L_{\mathrm{eq}})$ is diagonalizable, so in the resulting $I$-equivariant projective embedding $A_{s,\overline{k_w}} \hookrightarrow \PP^M$, the fixed locus $(\PP^M)^I$ is a disjoint union of at most $e$ projective eigenspaces. For any projective subscheme $X \subset \PP^M$ and any linear subspace $\Lambda = \bigcap_{j=1}^c H_j \subset \PP^M$, intersecting successively with the hyperplanes $H_j$---retaining irreducible components already contained in $H_j$ and applying B\'ezout's theorem to each component meeting $H_j$ properly---inductively keeps the sum of degrees of all reduced irreducible components of $X \cap \Lambda$ bounded above by $\deg(X)$, even in the presence of excess intersection. Applying this to $A_{s,\overline{k_w}}$ and summing over the at most $e$ eigenspaces yields
\[
(3e)^{g-q} \deg_{L_s}(Z) \;\le\; e (3e)^g \deg_{L_s}(A_s) \;=\; e (3e)^g g!\, h.
\]
On each connected component $C$ of $Z_{\overline{k_w}}$ (a translate of an abelian variety of dimension $g - q$), Riemann--Roch and Mumford's vanishing theorem for the ample bundle $L_s^m|_C$ give $h^0(C, L_s^m|_C) = m^{g-q}\deg_{L_s}(C)/(g-q)!$ (also valid when $g - q = 0$). Summing over components gives \eqref{eq:h0-Z}.
\end{proof}

Let $\calI \subset \calO_{\calA}$ be the ideal sheaf of $Z$ in the \emph{total scheme} $\calA$. For integers $m, n \ge 1$, put
\[
E_m := H^0(\calA, \calL^m), \qquad R_m := m^g h, \qquad S_{m,n} := H^0(\calA, \calI^n \calL^m), \qquad T_{m,n} := \pi^{-\lfloor n/2 \rfloor} S_{m,n}.
\]
By torsion-freeness and generic Riemann--Roch, $E_m$ is a free $R_w$-module of rank $R_m$, and it coincides with the canonical sup-norm unit ball in $H^0(A_{K'_w}, L^m)$: integral sections have norm at most $1$, and any pole along the generic point of $A_s$ is detected at a smooth point over a finite unramified extension avoiding the horizontal zero divisor. Moreover $\pi^n E_m \subset S_{m,n}$.

\begin{lemma}[Index and leading jet at a tame potentially good prime]
\label{lem:index-jet}
For all integers $m, n \ge 1$,
\begin{equation}
\label{eq:length-bound}
\length_{R_w}(E_m / S_{m,n}) \;\le\; \binom{n + q}{q + 1} h^0\bigl(Z, L_s^m|_Z\bigr).
\end{equation}
Moreover, for every nonzero $s' \in T_{m,n}$ and every $x \in A(\Q)$ of vanishing order $\ell := \ord_x s'$,
\begin{equation}
\label{eq:pg-jet}
-\log\|\operatorname{jet}_\ell s'(x)\|_w \;\ge\; \bigl(\lceil n/2 \rceil - \ell\bigr)\log N_w.
\end{equation}
\end{lemma}

\begin{proof}
Both closed immersions $Z \hookrightarrow A_s \hookrightarrow \calA$ are regular: locally around any point of $Z$, $\pi$ followed by lifts of $q$ local equations for $Z$ in $A_s$ forms a regular sequence generating $\calI$. The conormal exact sequence is
\[
0 \longrightarrow \calO_Z \xrightarrow{\;\cdot\pi\;} \calI/\calI^2 \longrightarrow N^\vee_{Z/A_s} \longrightarrow 0.
\]
By translation invariance on the smooth subgroup scheme $Z \subset A_s$, the conormal bundle $N^\vee_{Z/A_s}$ is trivial of rank $q$ (isomorphic to $(\Lie A_s / \Lie Z)^\vee \otimes_{k_w} \calO_Z$). No splitting of the sequence is required: the associated graded sheaf $\bigoplus_{i \ge 0} \calI^i/\calI^{i+1}$ is the symmetric algebra $\Sym^\bullet(\calI/\calI^2)$, and in degree $i$ the filtration induced by the subline $\calO_Z \hookrightarrow \calI/\calI^2$ has successive quotients isomorphic to $\Sym^{i-j}(N^\vee_{Z/A_s}) \cong \calO_Z^{\binom{i - j + q - 1}{q - 1}}$ for $0 \le j \le i$, hence total rank $\sum_{j=0}^i \binom{j + q - 1}{q - 1} = \binom{i + q}{q}$ of copies of $\calO_Z$. Using the injection $E_m / S_{m,n} \hookrightarrow H^0(\calA, \calL^m \otimes \calO_{\calA}/\calI^n)$ and subadditivity of length on global sections along the filtration by $\calI^i/\calI^{i+1}$ ($0 \le i < n$), where each $\calO_Z$-graded piece contributes at most $h^0(Z, L_s^m|_Z)$ to the $R_w$-length, we obtain
\[
\length_{R_w}(E_m / S_{m,n}) \;\le\; \sum_{i=0}^{n-1} \binom{i + q}{q} h^0(Z, L_s^m|_Z) \;=\; \binom{n + q}{q + 1} h^0(Z, L_s^m|_Z),
\]
proving \eqref{eq:length-bound}.

For \eqref{eq:pg-jet}, let $\bar{x} \in Z(k_w)$ be the reduction of $x \in A(\Q)$ (Lemma~\ref{lem:fixed-locus}). Choose smooth formal coordinates $t_1, \dots, t_g$ along the integral section extending $x$, so that $\widehat{\calO}_{\calA, \bar{x}} \cong R_w[[t_1, \dots, t_g]]$ with $x$ cut out by $(t_1, \dots, t_g)$. Because $Z$ passes through $\bar{x}$, the ideal $\calI \widehat{\calO}_{\calA, \bar{x}}$ is contained in the maximal ideal $\mathfrak{m}_{\bar{x}} = (\pi, t_1, \dots, t_g)$. In an integral trivialization of $\calL^m$ at $\bar{x}$, the power series of $\pi^{\lfloor n/2 \rfloor} s' \in S_{m,n}$ therefore lies in $(\pi, t_1, \dots, t_g)^n$. Every homogeneous term of degree $\ell$ in $(t_1, \dots, t_g)$ thus has every coefficient divisible by $\pi^{\max(n - \ell, 0)}$. Dividing back by $\pi^{\lfloor n/2 \rfloor}$ shows that the leading homogeneous Taylor form of degree $\ell$ of $s'$---which represents $\operatorname{jet}_\ell s'(x)$ in $\Sym^\ell((\Lie \calA)^\vee) \otimes x^*\calL^m$ with no factorial denominators (and with canonical norm $1$ on the integral trivialization of $\calL^m$ at $\bar{x}$)---lies in $\pi^{\lceil n/2 \rceil - \ell}$ times the integral lattice (since $\max(n - \ell, 0) - \lfloor n/2 \rfloor \ge n - \ell - \lfloor n/2 \rfloor = \lceil n/2 \rceil - \ell$ for every $\ell \ge 0$). This establishes \eqref{eq:pg-jet} in every tangent direction, including directions transverse to $Z$.
\end{proof}

Set $C_{\mathrm{deg}}(g) := (g + 1)^{g+1} 3^g D_G^{g+1} g!$. For any $0 < \lambda \le \min\bigl(\frac{1}{2}, \frac{1}{16 C_{\mathrm{deg}}(g)}\bigr)$ and $n := \lfloor \lambda m \rfloor$, combining \eqref{eq:h0-Z}, \eqref{eq:length-bound}, $e \le D_G$, and $\binom{n+q}{q+1} \le ((g+1)n)^{q+1}$ bounds $\length_{R_w}(E_m / S_{m,n})$ by $C_{\mathrm{deg}}(g)\lambda^{q+1} m R_m \le \frac{\lambda}{16} m R_m$. Hence for all $m \ge 8/\lambda$, noting $\lfloor n/2 \rfloor = \lfloor \lambda m / 2 \rfloor \ge \frac{\lambda}{2} m - 1$, the change in local log Haar volume at $w$ satisfies
\begin{equation}
\label{eq:pg-vol-gain}
\log\frac{\vol T_{m,n}}{\vol E_m}
\;=\; \bigl(\lfloor n/2 \rfloor R_m - \length_{R_w}(E_m / S_{m,n})\bigr)\log N_w
\;\ge\; \frac{\lambda}{4}\, m R_m \log N_w.
\end{equation}
This is a pure determinant gain; no containment $E_m \subset T_{m,n}$ is required.

\subsection{Nonnegative perturbations at semistable and infinite places}
\label{subsec:perturbations}

For each archimedean cell, we perturb the canonical adelic metric $\overline{L}$ to a continuous semipositive adelic metric $\overline{P}$ on the same line bundle $L$ by writing $\|\cdot\|_{P,w} = e^{-u_w}\|\cdot\|_{L,w}$ with $u_w \ge 0$. Set $u_w := 0$ at every finite place $w$ not lying above $B_{\mathrm{mult}}(A/\Q)$ (including all places above $S_G$ and $B_{\mathrm{pg}}(A/\Q)$; the lattice modification at $B_{\mathrm{pg}}$ is performed separately in \S\ref{subsec:hilbert-samuel}). Write $\mu_w := c_1(\overline{L})_w^g / \deg_L A$ for the canonical Chambert-Loir / Monge--Amp\`ere probability measure at $w$.

\begin{lemma}[Nonnegative finite perturbations at $B_{\mathrm{mult}}$]
\label{lem:finite-pert}
There exists an explicit constant $b_{\mathrm{mult}} = b_{\mathrm{mult}}(g) > 0$ depending only on $g$ such that for every place $w \mid p \in B_{\mathrm{mult}}(A/\Q)$, there is a continuous function $u_w \ge 0$ on $A^{\mathrm{an}}_{K'_w}$ defining a semipositive metric $\overline{P}_w$, vanishing at every point over \emph{every finite unramified extension} of $K'_w$, and satisfying
\begin{equation}
\label{eq:finite-pert-mean}
\int u_w\, d\mu_w \;\ge\; b_{\mathrm{mult}}\,(\#\Phi_w)^{-1/r_w}\log N_w.
\end{equation}
\end{lemma}

\begin{proof}
Work first over the completion of the maximal unramified extension $\widehat{(K'_w)^{\mathrm{unr}}}$, measuring tropical coordinates in valuation units $\ord_w(\pi_w) = 1$. By semistability, the torus of the Raynaud extension splits over a finite unramified extension. Let $X$ be its character lattice, $U := X^\vee$ (of rank $r := r_w \ge 1$), and $Y_{\mathrm{per}} \subset U$ the period lattice, so the tropical torus is $U_\R / Y_{\mathrm{per}}$. We recall three standard facts:
\begin{enumerate}
\item By \cite[\S\S6--7, Lemma~7.1 and Corollary~7.2]{dJS22}, the tropicalization of all unramified points lies in $U / Y_{\mathrm{per}}$ and $[U : Y_{\mathrm{per}}] = \#\Phi_w$ (the geometric component group). The polarization $L$ induces a positive-definite symmetric bilinear form $b$ on $U_\R$ satisfying $b(y, z) = \langle \lambda(y), z \rangle$ for $y \in Y_{\mathrm{per}}$, $z \in U_\R$, where $\lambda \colon Y_{\mathrm{per}} \to X$ is the polarization lattice map. In a $\Z$-basis of $U$, the Gram matrix $Q$ of $b$ satisfies
\[
\det Q \;=\; \frac{[X : \lambda(Y_{\mathrm{per}})]}{[U : Y_{\mathrm{per}}]} \;\ge\; (\#\Phi_w)^{-1}.
\]
\item A $Y_{\mathrm{per}}$-periodic function $f$ on $U_\R$ such that $\frac{1}{2}b(z, z) + f(z)$ is convex defines a semipositive metric upon multiplying the canonical metric by $N_w^{-f \circ \trop}$ \cite[Remark~8.1.3, Proposition~8.3.1, and (8.8)]{BGJK25} (see also \cite[\S4.3, Proposition~4.9, and Theorem~4.10]{GS23}): the canonical potential has Hessian $Q$ in valuation units up to an affine term, and rescaling by $\log N_w$ preserves convexity.
\item The tropical pushforward of $\mu_w$ is normalized Haar probability measure on $U_\R / Y_{\mathrm{per}}$. Indeed, over $\C_p$, for any torsion point $t$ killed by an integer $a > 0$, $[a]^*\overline{L} \cong \overline{L}^{a^2}$ isometrically and $[a] \circ t_t = [a]$, so $\mu_w$ is invariant under translation by torsion; dividing periods by $a$ in the Raynaud extension shows that torsion points tropicalize onto the dense subgroup $\bigcup_{a \ge 1} a^{-1}Y_{\mathrm{per}}/Y_{\mathrm{per}} \subset U_\R/Y_{\mathrm{per}}$, forcing Haar measure.
\end{enumerate}

Let $v_r$ be the Euclidean volume of the unit ball in $\R^r$ and set $k_r := 4 v_r^{-2/r}$. By Minkowski's convex body theorem applied to the dual lattice $X$ with quadratic form $Q^{-1}$, there exists $0 \neq u \in X$ with $\rho_u := u^t Q^{-1} u \le k_r (\det Q)^{-1/r}$. Define
\[
f(z) \;:=\; \frac{1 - \cos(2\pi\langle u, z \rangle)}{4\pi^2 \rho_u}.
\]
Then $f \ge 0$, $f$ is $U$-periodic, and $f$ vanishes on $U$ (hence on all unramified points). By Cauchy--Schwarz, the Hessian of $f$ is bounded below by $-u u^t / \rho_u \ge -Q$, so $\frac{1}{2}b(z, z) + f(z)$ is convex. Since $u \neq 0$, Haar integration gives $\int f = (4\pi^2 \rho_u)^{-1} \ge (4\pi^2 k_r)^{-1}(\#\Phi_w)^{-1/r}$.

Finally, $f \circ \trop$ is defined over the finite unramified splitting field of the torus; averaging over its finite Galois group descends $f \circ \trop$ to $A^{\mathrm{an}}_{K'_w}$ while preserving nonnegativity, vanishing on all finite unramified points, semipositivity, and the canonical integral \cite[Proposition~8.4.2 and \S8.4.3]{BGJK25}. Taking $u_w$ to be this descended average multiplied by $\log N_w$ and setting $b_{\mathrm{mult}} := \min_{1 \le r \le g} (4\pi^2 k_r)^{-1}$ gives \eqref{eq:finite-pert-mean}.
\end{proof}

\begin{lemma}[Nonnegative archimedean perturbation]
\label{lem:inf-pert}
There exist explicit positive constants $b_\infty = b_\infty(g)$ and $r_0 = r_0(g)$ depending only on $g$ such that for each archimedean cell, there is a complex-conjugation-invariant $C^2$ function $u_\infty \ge 0$ on $A(\C)$ defining a semipositive metric $\overline{P}_\infty$, having Haar mean at least $b_\infty \Delta_\infty(A, L)$, and vanishing on the Hermitian balls of radius $r_0$ around every point of $\Gamma^{[\le g]}$ in the universal cover. We use this same function $u_\infty$ at every embedding $\sigma \colon K' \hookrightarrow \C$.
\end{lemma}

\begin{proof}
With $v_g$ the unit-ball volume in $\R^g$, set $D'_g := (3/2)^{g(g-1)} 4^g / v_g^2$. We first record the Minkowski-reduction inequality $\prod_{i=1}^g y_{ii} \le D'_g \det Y$: let $\nu_1 \le \dots \le \nu_g$ be the successive minima of $\Z^g$ for the $Y$-norm, attained by linearly independent vectors $v^{(1)}, \dots, v^{(g)} \in \Z^g$. For each $i \in \{1, \dots, g\}$, because $v^{(1)}, \dots, v^{(i)}$ are linearly independent, they cannot all lie in $\operatorname{span}(e_1, \dots, e_{i-1})$, so at least one $w \in \{v^{(1)}, \dots, v^{(i)}\}$ has nonzero tail in coordinates $i, \dots, g$ and satisfies $\|w\|_Y \le \nu_i$. Setting $w' := w / \gcd(w_i, \dots, w_g)$ and letting $\tilde{w} \in \Z^g$ be obtained by rounding the first $i-1$ entries of $w'$ to integers, Minkowski minimality yields $\sqrt{y_{ii}} \le \|\tilde{w}\|_Y \le \|w'\|_Y + \frac{1}{2}\sum_{j<i}\sqrt{y_{jj}} \le \nu_i + \frac{1}{2}\sum_{j<i}\sqrt{y_{jj}} \le (3/2)^{i-1}\nu_i$ (by induction on $i$, since $1 + \frac{1}{2}\sum_{j=1}^{i-1}(3/2)^{j-1} = (3/2)^{i-1}$), and Minkowski's second theorem $\prod \nu_i \le 2^g \sqrt{\det Y}/v_g$ gives $\prod y_{ii} \le D'_g \det Y$. Hadamard's inequality on the $(g-1) \times (g-1)$ leading principal minor of $Y$ then gives $(Y^{-1})_{gg} \le D'_g / y_{gg}$.

In the last Betti circle coordinate $b_g \in \R/\Z$, all sums of $i$ points from a single cell ($0 \le i \le g$, counting $\{0\}$ as $i = 0$) lie in $g + 1$ closed arcs of individual lengths at most $1/(2(g+2))$. Their complement in $\R/\Z$ has total length at least $1/2$ and at most $g + 1$ connected components, hence contains an interval of length $2a_0$ with $a_0 := 1/(4(g+1))$. On its middle subinterval $[b_*, b_* + a_0]$, set $\psi(b) := \sin^4(\pi(b - b_*)/a_0)$ and set $\psi := 0$ elsewhere. Then $\psi$ is $C^2$ on $\R/\Z$ with mean $3a_0/8$ and $|\psi''| \le 4\pi^2/a_0^2$. Define
\[
u_\infty^0(z) \;:=\; \frac{a_0^2\, y_{gg}}{4\pi D'_g}\, \psi\bigl(b_g(z)\bigr).
\]
In Hermitian orthonormal coordinates $z = z_0 + Y^{1/2}\zeta$ on the universal cover, the linear part of $b_g$ is row $g$ of $Y^{-1/2}$ applied to $\operatorname{Im}\zeta$, whose Euclidean norm is $\sqrt{(Y^{-1})_{gg}} \le \sqrt{D'_g / y_{gg}}$. Because the canonical local weight has complex Hessian $(\pi/2)\id$ (norm $\exp(-\pi|\zeta|^2/2)$ in a local holomorphic frame \cite[\S\S2.1--2.2]{Gau19}), the complex Hessian of $u_\infty^0$ has operator norm at most $\frac{a_0^2 y_{gg}}{4\pi D'_g} \cdot \frac{1}{4}\cdot\frac{4\pi^2}{a_0^2}\cdot\frac{D'_g}{y_{gg}} = \pi/4 < \pi/2$, proving semipositivity. Since Haar probability pushes forward to Lebesgue measure on the circle $b_g \in \R/\Z$ and $y_{gg} \ge \Delta_\infty/g$, taking
\[
b_\infty \;:=\; \frac{3 a_0^3}{32\pi g D'_g}, \qquad r_0 \;:=\; \frac{a_0}{4}\sqrt{\frac{\sqrt{3}}{2 D'_g}}
\]
gives mean $\int u_\infty^0 \ge b_\infty \Delta_\infty$. On any Hermitian ball of radius $r_0$, the displacement in $b_g$ is at most $r_0\sqrt{D'_g/y_{gg}} \le r_0\sqrt{D'_g / (\sqrt{3}/2)} = a_0/4$, strictly inside the $a_0/2$ safety margin on each side of $[b_*, b_* + a_0]$.

Finally, let $u_\infty$ be the average of $u_\infty^0$ and its complex-conjugate pullback. Complex conjugation is an anti-isometry for the polarized complex structure preserving Haar probability, and every point of $\Gamma^{[\le g]} \subset A(\Q)$ is fixed by conjugation; thus $u_\infty$ retains all asserted properties.
\end{proof}

\subsection{Arithmetic Hilbert--Samuel and the modified lattice}
\label{subsec:hilbert-samuel}

Divide all arithmetic intersection numbers by $d_{K'}$. Define the dimension-only constants
\[
\beta := \frac{\min(b_{\mathrm{mult}}, b_\infty)}{4(g+1)}, \qquad
r_* := \min\!\left\{r_0,\; \frac{1}{2},\; \sqrt{\frac{\beta y_*}{2\pi}}\right\}, \qquad
U_g := 1 + \log\!\left(\frac{\sqrt{g}}{r_*}\right),
\]
\[
\lambda_0 := \min\!\left\{\frac{1}{2},\; \frac{1}{16 C_{\mathrm{deg}}(g)},\; \frac{\beta y_*}{2 U_g}\right\}, \qquad
n := \lfloor \lambda_0 m \rfloor, \qquad
\Delta_{\mathrm{met}} := \Delta_{\mathrm{mult}}(A) + \Delta_\infty(A, L).
\]
In particular, $\Delta_{\mathrm{met}} \ge y_* = \frac{\sqrt{3}}{2} g > 0$.

\begin{lemma}[Existence of an integrally vanishing small section]
\label{lem:hilbert-samuel}
For each archimedean cell and every sufficiently large integer $m$, there exists a nonzero section $s' \in H^0(A_{K'}, L^m)$ satisfying
\begin{equation}
\label{eq:small-section}
\begin{cases}
s' \in T_{m,n} & \text{for all } w \mid p \in B_{\mathrm{pg}}(A/\Q),\\
\|s'\|_{P,w,\sup} \le 1 & \text{for all other finite places } w \text{ of } K',\\
\|s'\|_{P,\sigma,\sup} \le \exp(-m\beta\,\Delta_{\mathrm{met}}) & \text{for all embeddings } \sigma \colon K' \hookrightarrow \C,
\end{cases}
\end{equation}
where all sup norms are analytic sup norms.
\end{lemma}

\begin{proof}
The canonical top self-intersection $\overline{L}^{g+1}$ vanishes (pulling back by $[2]$ multiplies it by both $4^{g+1}$ and $4^g$). Both $\overline{P}$ and $\overline{L}$ are continuous semipositive adelic line bundles. By multilinearity and the local intersection formula with a metrized trivial bundle,
\begin{equation}
\label{eq:P-top-int}
\begin{aligned}
\overline{P}^{g+1}
  &= \sum_{i=0}^g (\overline{P} - \overline{L})\cdot \overline{P}^i \cdot \overline{L}^{g-i}
   = \frac{1}{d_{K'}}\sum_w \sum_{i=0}^g \int u_w\, c_1(\overline{P})_w^i c_1(\overline{L})_w^{g-i}\\
  &\ge \frac{\deg_L A}{d_{K'}}\sum_w \int u_w\, d\mu_w
   \ge 4(g+1)\beta\, (\deg_L A)\,\Delta_{\mathrm{met}},
\end{aligned}
\end{equation}
where every mixed measure $c_1(\overline{P})_w^i c_1(\overline{L})_w^{g-i}$ is nonnegative so dropping $i \ge 1$ avoids all signed higher-derivative bounds, and the archimedean term contributes $\int u_\infty \ge b_\infty\Delta_\infty$ once after dividing by $d_{K'}$ since every embedding uses the same $u_\infty$.

Let $\Lambda_m \subset H^0(A_{K'}, L^m)$ be the intersection of the finite sup-norm unit balls of $m\overline{P}$, and let $\calB_m$ be the product of the archimedean sup-norm unit balls in $H^0(A_{K'}, L^m) \otimes_\Q \R \cong \R^{d_{K'} R_m}$. By the arithmetic $\chi$-volume Hilbert--Samuel theorem \cite[Theorem-Definition~3.2.1, (3.5), and Theorem~4.5.1]{CM24} (applicable to the geometrically integral projective variety $A_{K'}$, ample $L$, and continuous semipositive adelic metric $\overline{P}$),
\begin{equation}
\label{eq:hs-chi}
\log\frac{\vol \calB_m}{\covol \Lambda_m}
\;=\; d_{K'}\,\frac{m^{g+1}}{(g+1)!}\,\overline{P}^{g+1} + o_{A, L, K'}(m R_m) \qquad (m \to \infty),
\end{equation}
where little-oh is taken with $(A, L, K')$ and the cell fixed. To match normalizations between determinant norms in \cite{CM24} and sup-ball volumes: at a finite place $w$, the sup norm lies between the unit-ball lattice norm and $N_w^{-1}$ times it (costing at most $R_m\log N_w$), and outside a fixed finite set of places of good reduction the model sup norm already takes values in the value group; at infinity, John's theorem replaces each complex symmetric unit ball by a Hermitian ellipsoid of distortion at most $\sqrt{2 R_m}$, changing log volumes by $O_g(d_{K'} R_m \log(2 R_m))$; and passing from adelic degrees to Euclidean covolumes (including the unit-ball Stirling term at each archimedean place) contributes $-\frac{1}{2}R_m\log|\Disc(K'/\Q)| + O(d_{K'} R_m \log(2 R_m))$. All three discrepancies are $o(m R_m)$ for fixed $A, L, K'$, requiring no uniform discriminant bound.

Combining \eqref{eq:P-top-int}, \eqref{eq:hs-chi}, and $R_m = m^g\deg_L A / g!$ yields
\[
\log\frac{\vol \calB_m}{\covol \Lambda_m} \;\ge\; 4 d_{K'} m R_m \beta \Delta_{\mathrm{met}} + o(m R_m).
\]
Now replace $E_m$ locally by $T_{m,n}$ at every place $w \mid p \in B_{\mathrm{pg}}(A/\Q)$ (comparing both lattices to their intersection shows local volume ratios multiply). By \eqref{eq:pg-vol-gain}, this increases $\log(\vol \calB_m / \covol \Lambda_m)$ by at least $d_{K'} m R_m (\lambda_0/4)\Delta_{\mathrm{pg}} \ge 0$. Shrinking all archimedean radii by $\exp(-m\beta\Delta_{\mathrm{met}})$ reduces the log ratio by $d_{K'} m R_m \beta\Delta_{\mathrm{met}}$, leaving at least $3 d_{K'} m R_m \beta\Delta_{\mathrm{met}} + o(m R_m)$, which exceeds $d_{K'} R_m \log 2$ for all sufficiently large $m$. Minkowski's convex body theorem then yields a nonzero section $s'$ satisfying \eqref{eq:small-section}.
\end{proof}

\subsection{Norm descent and local jet evaluation}
\label{subsec:norm-eval}

Take $s' \in H^0(A_{K'}, L^m) \setminus \{0\}$ from Lemma~\ref{lem:hilbert-samuel} and form the Galois norm
\[
s \;:=\; \prod_{\gamma \in \Gal(K'/\Q)} \gamma(s') \;\in\; H^0(A, L^{m d_{K'}}) \setminus \{0\},
\]
which descends to $\Q$ by Galois invariance and is nonzero by geometric integrality. Set $T := \lfloor g m d_{K'} / N \rfloor + 1$ and $\Gamma_0 := \Gamma \cup \{0\}$. If $s$ vanished to order at least $g T$ at every point of $\Gamma^{[\le g]} = \{x_1 + \dots + x_g : x_i \in \Gamma_0\}$, then Nakamaye's multiplicity estimate \cite{Nak07} in the precise abelian-variety form of \cite[proof of Proposition~6.7, p.~733]{GR25} would produce a proper geometric abelian subvariety $A' \subsetneq A$ of codimension $t := g - \dim A' \ge 1$ satisfying
\[
T^t \,\#\frac{\Gamma_0 + A'}{A'}\,\deg_L A' \;\le\; (m d_{K'})^t \deg_L A.
\]
Using $\#((\Gamma_0 + A')/A') \ge \#((\Gamma + A')/A')$, Riemann--Roch ($\deg_L A' = (g-t)!\,h^0(A', L|_{A'})$), and the definition \eqref{eq:N-def} of $N$ (which equals the geometric minimum by \cite[Lemma~6.1]{GR25}), this would imply $(T N / (m d_{K'}))^t \le g!/(g-t)! \le g^t$, contradicting $T > g m d_{K'} / N$.

Hence there exists a \emph{rational} point $x \in \Gamma^{[\le g]} \subset A(\Q)$ with $\ord_x s < g T$. Because $x$ is $\Q$-rational, every Galois conjugate $\gamma(s')$ has the same vanishing order at $x$, and vanishing orders add in the regular local ring $\calO_{A_{K'}, x}$ (whose associated graded ring is a polynomial ring). Thus
\[
\ell \;:=\; \ord_x s' \;=\; \frac{\ord_x s}{d_{K'}} \;<\; \frac{g^2 m}{N} + \frac{g}{d_{K'}}.
\]
When $N > N_{\mathrm{thresh}} = 8g^2/\lambda_0$, we have $\ell / m < \lambda_0 / 4$ (in fact $\ell < \lambda_0 m / 8 + g/d_{K'}$) for all sufficiently large $m$. We evaluate the nonzero leading jet $\operatorname{jet}_\ell s'(x)$ in $\Sym^\ell((\Lie A_{K'})^\vee) \otimes x^* L^m$ (using translation by $x$ to identify cotangents, as in \cite[\S2.2]{Gau19}) at every place of $K'$:

\begin{itemize}
\item \emph{Potentially good places $w \mid p \in B_{\mathrm{pg}}(A/\Q)$:} By Lemma~\ref{lem:index-jet} \eqref{eq:pg-jet}, since $n \ge \lambda_0 m - 1$ and $\ell < \lambda_0 m / 8 + g/d_{K'}$, for all sufficiently large $m$ we have
\[
-\log\|\operatorname{jet}_\ell s'(x)\|_w \;\ge\; (\lceil n/2 \rceil - \ell)\log N_w \;\ge\; \frac{\lambda_0}{4}\, m \log N_w.
\]
\item \emph{All other finite places $w$ of $K'$ (including $B_{\mathrm{mult}}$ and $S_G$):} We prove $\|\operatorname{jet}_\ell s'(x)\|_w \le 1$. Let $\calN$ be the full N\'eron model of $A_{K'_w}$ over $\calO_{K'_w}$, and let $a \ge 1$ kill the geometric component group $\Phi_w$. By \cite[Lemma~2.1]{dJS22}, $L^{2a}$ admits a unique rigidified cubical extension $\calM$ to $\calN$. On sections over any finite unramified extension $F/K'_w$, the fiber metric from $\calM$ equals the canonical metric of $L^{2a}$ \cite[Proposition~10.1]{dJS22} (passing to $\widehat{(K'_w)^{\mathrm{unr}}}$ preserves N\'eron models, uniformizers, and cubical extensions; equivalently, $[2]^*\calM \cong \calM^4$ forces the bounded log-ratio of the two metrics on the compact group $A(F)$ to vanish identically).

By \eqref{eq:small-section} and Lemma~\ref{lem:finite-pert} (with $u_w = 0$ outside $B_{\mathrm{mult}}$), every point $y$ over any finite unramified extension $F/K'_w$ satisfies $\|s'(y)\|_{L,w} = \|s'(y)\|_{P,w} \le 1$ (with respect to the unique extension of $|\cdot|_w$ from $K'_w$ to $F$). Hence $(s')^{2a}$ is integral in $\calM^m$ along every component of the special fiber of $\calN$: if its vertical order along some component were negative, picking a smooth point of that component away from the closure of horizontal zeros over a finite residue extension and lifting smoothly to an unramified extension would yield norm $> 1$, impossible. Having no horizontal poles, regularity of $\calN$ forces $(s')^{2a} \in H^0(\calN, \calM^m)$. In smooth local parameters centered at the integral section of $x$, its jet of degree $2a\ell$ is integral and equals the $2a$-th power of $\operatorname{jet}_\ell s'(x)$. Because the symmetric quotient lattice is spanned by the distinct monomials in a cotangent basis (with no factorials), its norm is the Gauss norm, which is multiplicative on homogeneous polynomials. Writing $\operatorname{jet}_\ell s'(x) = P_\ell \otimes e^{\otimes m}$ for any nonzero $e \in x^* L$, agreement of fiber metrics gives $(\|P_\ell\|_{\mathrm{Gauss}} \|e\|_{L,w}^m)^{2a} = \|\operatorname{jet}_{2a\ell}((s')^{2a})(x)\|_{\calM^m,w} \le 1$, proving $\|\operatorname{jet}_\ell s'(x)\|_w \le 1$.
\item \emph{Archimedean embeddings $\sigma \colon K' \hookrightarrow \C$:} Choose Hermitian orthonormal coordinates $\zeta$ centered at a lift of $x$ on the universal cover and a local holomorphic frame in which $s'$ is represented by a holomorphic function $\vartheta(\zeta)$ with canonical norm $|\vartheta(\zeta)|\exp(-\pi m |\zeta|^2/2)$ (obtained from the standard theta frame by removing the constant and linear terms of the translated weight). On the closed polydisc of coordinate radii $r_*/\sqrt{g}$, every point lies in the Euclidean ball of radius $r_* \le r_0$, where $u_\infty = 0$ by Lemma~\ref{lem:inf-pert}. Hence \eqref{eq:small-section} yields
\[
|\vartheta(\zeta)| \;\le\; \exp\bigl(-m\beta\,\Delta_{\mathrm{met}} + \tfrac{\pi}{2} m r_*^2\bigr).
\]
By Cauchy's coefficient inequality, every homogeneous Taylor coefficient of degree $\ell$ is bounded by the right-hand side times $(\sqrt{g}/r_*)^\ell$. Each monomial in the quotient symmetric power has norm at most $1$ and there are at most $(\ell + 1)^g$ monomials, so
\[
\log\|\operatorname{jet}_\ell s'(x)\|_\sigma \;\le\; -m\beta\,\Delta_{\mathrm{met}} + \frac{\pi}{2} m r_*^2 + \ell U_g + g\log(\ell + 1) \;\le\; -\frac{1}{2} m\beta\,\Delta_{\mathrm{met}}
\]
for all sufficiently large $m$ (valid for $\ell = 0$ as well): by our choices of $r_*$ and $\lambda_0$ and $\Delta_{\mathrm{met}} \ge y_*$, the three error terms are at most $\frac{1}{4}m\beta y_*$, $\frac{1}{8}m\beta y_*$, and eventually $\frac{1}{8}m\beta y_*$. Since $x$ is $\Q$-rational and $u_\infty$ is shared across all embeddings, this bound holds for every $\sigma \colon K' \hookrightarrow \C$.
\end{itemize}

Summing over all places of $K'$ and dividing by $d_{K'}$ proves \eqref{eq:master-jet} with $\alpha_{\mathrm{mult}} := \alpha_\infty := \beta/2$ and $\alpha_{\mathrm{pg}} := \lambda_0/4$. (Notice that the contribution of $\Delta_{\mathrm{mult}}$ is harvested via the archimedean radius in Lemma~\ref{lem:hilbert-samuel}; it is never double-counted at finite places.)

\subsection{Comparison of slopes and completion of Proposition~\ref{prop:master-eval}}
\label{subsec:slope-comp}

Fix a nonzero $K'$-rational vector $e \in x^* L^m$ and write the nonzero leading jet as $j := \operatorname{jet}_\ell s'(x) = u \otimes e$ with $0 \neq u \in \Sym^\ell(\calE)$, where $\calE := (\Lie A_{K'})^\vee$ carries the dual N\'eron/Hermitian metrics of \S\ref{subsec:jets-statement}. By the product formula for the canonical metric on $x^* L^m$, we have $-d_{K'}^{-1}\sum_w \log\|e\|_w = m\hhat_L(x)$. Bounding the Arakelov degree of the line $K' u \subset \Sym^\ell \calE$ by the maximal slope $\widehat{\mu}_{\max}(\Sym^\ell \calE)$ gives
\begin{equation}
\label{eq:slope-upper}
\begin{aligned}
-\frac{1}{d_{K'}}\sum_w \log\|j\|_w
  &\le m\hhat_L(x) + \widehat{\mu}_{\max}(\Sym^\ell \calE)\\
  &\le m\hhat_L(x) + \ell\bigl(\widehat{\mu}_{\max}(\calE) + 2g\log g\bigr)\\
  &\le m\hhat_L(x) + \ell\, C_{\mathrm{cot}}(g)(H + \log h).
\end{aligned}
\end{equation}
Here the second inequality is Gaudron's symmetric-power slope theorem \cite[Theorem~7.1(2)]{Gau08} for a Hermitian adelic vector bundle $\calE$ of rank $g$ over a number field with $\Sym^\ell(\calE)$ endowed with the quotient metric from $\calE^{\otimes\ell}$ (giving $0 \le \widehat{\mu}_{\max}(\Sym^\ell\calE) - \ell\widehat{\mu}_{\max}(\calE) \le 2\ell g\log g$), and the third is Gaudron's cotangent slope bound \cite[Proposition~4.6, pp.~446--447]{Gau19} over the semistable field $K'$ (for the same dual N\'eron/Hermitian metric on $\calE$):
\[
\widehat{\mu}_{\max}(\calE) \;\le\; (0.6g + 1) h_F(A) + \tfrac{1}{2}(g/2 + 1)\log h + g^2\log(15.2g),
\]
where $h_F(A) = \hFal(A) - \frac{g}{2}\log\pi \le H$ and $\frac{1}{2}(g/2 + 1) < C_{\mathrm{cot}}(g) := 0.6g + 1 + g^2\log(15.2g) + 2g\log g$.

Finally, put $c_{\mathrm{sm}} := \alpha/(2g^2)$ and $C_{\mathrm{eval}} := 2g^2 C_{\mathrm{cot}}(g)/\alpha$. Under the small-height assumption $\max_\Gamma \hhat_L \le c_{\mathrm{sm}}\Delta_{\mathrm{tot}}$, Cauchy--Schwarz for the quadratic form $\hhat_L$ gives $\hhat_L(x) \le g^2 \max_\Gamma \hhat_L \le \frac{1}{2}\alpha\Delta_{\mathrm{tot}}$ for every $x \in \Gamma^{[\le g]}$. If $N > N_{\mathrm{thresh}}$, combining \eqref{eq:master-jet} and \eqref{eq:slope-upper}, dividing by $m$, and letting $m \to \infty$ (with $A, L, K', \Gamma$ fixed) gives
\[
\frac{1}{2}\alpha\,\Delta_{\mathrm{tot}}(A, L) \;\le\; \frac{g^2}{N}\, C_{\mathrm{cot}}(g)(H + \log h),
\]
establishing \eqref{eq:master-N-bound} and completing the proof of Proposition~\ref{prop:master-eval}. \hfill$\square$

\section{Universal linear slope floor and higher-dimensional Merel}
\label{sec:merel}

Throughout this section we work in the setup of Section~\ref{sec:prelim} and assume Hypothesis~(S) of \eqref{eq:szpiro-Q} up to the needed dimension. Every constant named below depends solely on the indicated dimension or degree parameters and is given by an explicit recursive formula in terms of $(C_1^{\Q}, C_2)$ and the explicit constants of Section~\ref{sec:jets} and \cite{GR14b}.

\subsection{The three-case universal linear slope floor}
\label{subsec:slope-floor}

For any $g$-dimensional abelian variety $A/\Q$, define the bad-prime log sums outside $S_G$ by
\[
S_{\mathrm{mult}}(A) \;:=\; \sum_{p \in B_{\mathrm{mult}}(A/\Q)} \log p,
\qquad
S_{\mathrm{pg}}(A) \;:=\; \sum_{p \in B_{\mathrm{pg}}(A/\Q)} \log p.
\]
Under Hypothesis~\textup{(S$_g$)} \eqref{eq:szpiro-Q}, absorbing the fixed finite set $S_G$ into the constant $\widetilde{C}_2(g) := C_2(g) + C_1^{\Q}(g)\sum_{p \in S_G \setminus \{\infty\}} \log p$ yields
\begin{equation}
\label{eq:szpiro-S}
\hFal(A) \;\le\; C_1^{\Q}(g)\bigl(S_{\mathrm{mult}}(A) + S_{\mathrm{pg}}(A)\bigr) + \widetilde{C}_2(g).
\end{equation}
We first record exact local lower bounds on each summand of $\Delta_{\mathrm{tot}}(A, L) = \Delta_{\mathrm{mult}}(A) + \Delta_{\mathrm{pg}}(A) + \Delta_\infty(A, L)$ from \eqref{eq:delta-defs}.

\begin{lemma}[Exact local lower bounds on $\Delta_{\mathrm{mult}}$, $\Delta_{\mathrm{pg}}$, and $\Delta_\infty$]
\label{lem:local-floors}
For every $g$-dimensional abelian variety $A/\Q$ and every symmetric ample line bundle $L$ on $A/\Q$, setting $H := \max\{\hFal(A), 1\}$ and $C_3(g) := 96 + 96g\log(\pi\sqrt{2})$, we have:
\begin{enumerate}
\item \emph{(Multiplicative Cauchy--Schwarz via de Jong--Shokrieh)}
\begin{equation}
\label{eq:floor-mult}
\Delta_{\mathrm{mult}}(A) \;\ge\; \frac{S_{\mathrm{mult}}(A)^2}{D_G^2\, C_3(g)\, H}.
\end{equation}
\item \emph{(Tame potentially good floor)}
\begin{equation}
\label{eq:floor-pg}
\Delta_{\mathrm{pg}}(A) \;=\; \sum_{p \in B_{\mathrm{pg}}(A/\Q)} \frac{\log p}{e_p} \;\ge\; \frac{S_{\mathrm{pg}}(A)}{D_G}.
\end{equation}
\item \emph{(Archimedean Siegel-reduction floor)}
\begin{equation}
\label{eq:floor-inf}
\Delta_\infty(A, L) \;\ge\; \frac{\sqrt{3}}{2}\, g.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For each $p \in B_{\mathrm{mult}}(A/\Q)$, every place $w \mid p$ of $K' = \Q(Z(A)[n_G])$ has the same ramification index $e_p \le d_{K'} \le D_G$, residue degree $f_p$, toric rank $r_p \in \{1, \dots, g\}$, and geometric component-group order $\#\Phi_p$, with $\sum_{w \mid p} e_p f_p = d_{K'}$. Thus
\[
\frac{1}{d_{K'}}\sum_{w \mid p \in B_{\mathrm{mult}}} \log N_w \;=\; \sum_{p \in B_{\mathrm{mult}}} \frac{\log p}{e_p} \;\ge\; \frac{S_{\mathrm{mult}}(A)}{D_G}.
\]
Applying Cauchy--Schwarz over $\{w \in M_{K'}^0 : w \mid p \in B_{\mathrm{mult}}(A/\Q)\}$ to $a_w = (\#\Phi_w)^{1/(2r_w)}\sqrt{\log N_w}$ and $b_w = (\#\Phi_w)^{-1/(2r_w)}\sqrt{\log N_w}$ yields
\[
\left(\frac{1}{d_{K'}}\sum_{w \mid p \in B_{\mathrm{mult}}} (\#\Phi_w)^{1/r_w}\log N_w\right)\cdot \Delta_{\mathrm{mult}}(A)
\;\ge\; \left(\frac{1}{d_{K'}}\sum_{w \mid p \in B_{\mathrm{mult}}} \log N_w\right)^2
\;\ge\; \frac{S_{\mathrm{mult}}(A)^2}{D_G^2}.
\]
Because $A_{K'}$ is semistable everywhere over $K'$, the first factor on the left is at most the full non-archimedean boundary height $h_{\partial,\mathrm{fin}}(A_{K'})$. By \eqref{eq:djs-boundary} (proved from \cite[Theorems~A and~B]{dJS22} in \S\ref{subsec:heights}),
\[
h_{\partial,\mathrm{fin}}(A_{K'}) \;\le\; 96\,\hFal(A) + 96g\log(\pi\sqrt{2}) \;\le\; C_3(g)\, H,
\]
which remains valid when $\hFal(A) < 0$ since $96 > 0$ and $H \ge 1$. Dividing by $C_3(g)\, H > 0$ gives \eqref{eq:floor-mult}.

(2) Since $e_p \le d_{K'} \le D_G$ for every $p \in B_{\mathrm{pg}}(A/\Q)$, \eqref{eq:floor-pg} is immediate from \eqref{eq:delta-defs}.

(3) This was already verified in \S\ref{subsec:jets-statement}: Siegel reduction of $\tau = X + iY$ implies $y_{gg} \ge \dots \ge y_{11} \ge \sqrt{3}/2$, hence $\Delta_\infty(A, L) = \Tr(Y) \ge \frac{\sqrt{3}}{2} g$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Latex,
  font=\footnotesize,
  every node/.style={inner sep=1.8pt},
  exclfill/.style={fill=red!20},
  exclpat/.style={pattern=north west lines, pattern color=red!48!black!24},
  case2fill/.style={fill=green!48!teal!22},
  case3fill/.style={fill=blue!32!teal!18},
  bothfill/.style={fill=green!42!teal!30},
  bothhatch/.style={pattern=north east lines, pattern color=blue!40!teal!40},
  case1fill/.style={fill=green!38!lime!20},
  callout/.style={draw=black!55, fill=white, fill opacity=1, text opacity=1, rounded corners=2pt, inner sep=2.2pt, align=center, line width=0.45pt}
]

\node[font=\small\bfseries, anchor=south] at (7.35, 5.76)
  {Three-Case Universal Linear Slope Floor: $\Delta_{\mathrm{tot}}(A, L) \ge c_*(g)\max\{h_{\mathrm{Fal}}(A), 1\}$};
\node[font=\fontsize{6.5}{7.6}\selectfont, text=black!72, anchor=south] at (7.35, 5.40)
  {Normalized bad-prime quadrant $(x, y) = (S_{\mathrm{mult}}/H,\, S_{\mathrm{pg}}/H)$ for $H > H_0(g)$ (left) and universal floor handoff across all $H \ge 1$ (right)};

\begin{scope}[shift={(0.90, 0.72)}]
  \node[font=\scriptsize\bfseries, anchor=south] at (2.88, 4.34)
    {(a) Large-height regime $H = h_{\mathrm{Fal}}(A) > H_0(g)$};

  \fill[case2fill] (0, 1.60) rectangle (1.60, 4.15);
  \fill[case3fill] (1.60, 0) rectangle (5.75, 1.60);
  \fill[bothfill]  (1.60, 1.60) rectangle (5.75, 4.15);
  \fill[bothhatch] (1.60, 1.60) rectangle (5.75, 4.15);

  \fill[exclfill] (0, 0) -- (3.20, 0) -- (0, 3.20) -- cycle;
  \fill[exclpat]  (0, 0) -- (3.20, 0) -- (0, 3.20) -- cycle;
  \draw[red!72!black, line width=1.20pt] (3.20, 0) -- (0, 3.20);

  \draw[green!42!black, dashed, line width=0.80pt] (1.60, 1.60) -- (5.75, 1.60);
  \draw[blue!48!black, dashed, line width=0.80pt] (1.60, 1.60) -- (1.60, 4.15);
  \draw[gray!55, densely dotted, line width=0.55pt] (0, 1.60) -- (1.60, 1.60);
  \draw[gray!55, densely dotted, line width=0.55pt] (1.60, 0) -- (1.60, 1.60);
  \fill[black] (1.60, 1.60) circle (2.2pt);
  \draw[white, line width=0.5pt] (1.60, 1.60) circle (2.2pt);

  \node[font=\fontsize{5.1}{6.2}\selectfont, text=red!68!black, align=center, fill=red!18, fill opacity=0.92, text opacity=1, inner sep=1.6pt, rounded corners=1.5pt] at (1.00, 0.78)
    {\textbf{EXCLUDED}\\ by Hyp.~(S$_g$):\\ $x + y \le \tfrac{1}{2 C_1^{\mathbb{Q}}}$};

  \node[callout, draw=green!45!black, font=\fontsize{4.7}{5.7}\selectfont, inner sep=1.8pt] at (2.40, 3.44)
    {\textbf{\color{green!35!black}Case 2} ($y \ge (4C_1^{\mathbb{Q}})^{-1}$):\\
     $\mathcal{I}^n$ jet engine on $B_{\mathrm{pg}}$\\
     $\Delta_{\mathrm{pg}}/H \ge (4 D_G C_1^{\mathbb{Q}})^{-1}$};

  \node[callout, draw=blue!50!black, font=\fontsize{4.7}{5.7}\selectfont, inner sep=1.8pt] at (4.36, 0.92)
    {\textbf{\color{blue!45!black}Case 3} ($x \ge (4C_1^{\mathbb{Q}})^{-1}$):\\
     de Jong--Shokrieh + C--S\\
     $\Delta_{\mathrm{mult}}/H \ge x^2/(D_G^2 C_3(g))$};

  \node[callout, draw=teal!65!black, font=\fontsize{4.9}{5.9}\selectfont, inner sep=1.9pt] at (4.54, 2.38)
    {\textbf{\color{teal!60!black}Cases 2 \& 3}\\ both active};

  \draw[->, line width=0.75pt] (0, 0) -- (5.92, 0);
  \draw[->, line width=0.75pt] (0, 0) -- (0, 4.30);
  \draw (1.60, 0) -- (1.60, -0.09) node[below, font=\fontsize{5.6}{6.6}\selectfont] {$\tfrac{1}{4C_1^{\mathbb{Q}}}$};
  \draw (3.20, 0) -- (3.20, -0.09) node[below, font=\fontsize{5.6}{6.6}\selectfont] {$\tfrac{1}{2C_1^{\mathbb{Q}}}$};
  \draw (0, 1.60) -- (-0.09, 1.60) node[left, font=\fontsize{5.6}{6.6}\selectfont] {$\tfrac{1}{4C_1^{\mathbb{Q}}}$};
  \draw (0, 3.20) -- (-0.09, 3.20) node[left, font=\fontsize{5.6}{6.6}\selectfont] {$\tfrac{1}{2C_1^{\mathbb{Q}}}$};
  \node[anchor=north, font=\scriptsize] at (2.88, -0.48) {$x = S_{\mathrm{mult}}(A)/H$};
  \node[rotate=90, anchor=south, font=\scriptsize] at (-0.64, 2.12) {$y = S_{\mathrm{pg}}(A)/H$};
\end{scope}

\begin{scope}[shift={(8.55, 0.72)}]
  \node[font=\scriptsize\bfseries, anchor=south] at (2.85, 4.34)
    {(b) All-regime floor handoff across $H \ge 1$};

  \fill[case1fill] (0.45, 0) rectangle (2.95, 4.10);
  \fill[green!45!teal!12] (2.95, 0) rectangle (5.65, 4.10);
  \draw[black!55, dashed, line width=0.75pt] (2.95, 0) -- (2.95, 4.10);

  \draw[green!42!black, line width=1.25pt] (0.45, 2.25) -- (2.95, 2.25);
  \draw[green!42!black!55, densely dashed, line width=0.75pt] (2.95, 2.25) -- (5.65, 2.25);
  \draw[green!42!black, line width=1.10pt, densely dotted] (0, 0) -- (2.95, 2.25);

  \draw[blue!52!black, line width=1.20pt] (2.95, 1.770) -- (5.65, 3.390);
  \draw[red!70!black, line width=1.20pt, dashed] (0.45, 0.270) -- (5.65, 3.390);

  \fill[green!42!black] (2.95, 2.25) circle (2.1pt);
  \fill[blue!52!black]  (2.95, 1.770) circle (2.1pt);

  \node[callout, draw=green!45!black, font=\fontsize{4.5}{5.5}\selectfont, inner sep=1.8pt] at (1.70, 3.34)
    {\textbf{\color{green!35!black}Case 1} ($1 \le H \le H_0$):\\
     $\Delta_\infty \ge \tfrac{\sqrt{3}}{2} g$\\
     $\implies \Delta_{\mathrm{tot}} \ge \tfrac{\sqrt{3}\,g}{2 H_0}\, H$};

  \node[callout, draw=blue!50!black, font=\fontsize{4.5}{5.5}\selectfont, inner sep=1.8pt] at (4.30, 3.68)
    {\textbf{\color{blue!45!black}Cases 2 \& 3} ($H > H_0$):\\
     non-arch.\ floor $\ge c_*(g)\, H$};

  \node[font=\fontsize{4.5}{5.4}\selectfont, text=black!80, align=center] at (1.96, 0.36)
    {wild-$S_G$-only \&\\ small/neg.\ $h_{\mathrm{Fal}}$};

  \node[font=\fontsize{5.0}{6.0}\selectfont, text=red!70!black, rotate=30.96, anchor=north west, inner sep=1.0pt] at (3.12, 1.66)
    {\textbf{Universal floor $c_*(g)\, H$}};

  \draw[->, line width=0.75pt] (0, 0) -- (5.82, 0);
  \draw[->, line width=0.75pt] (0, 0) -- (0, 4.30);
  \draw (0.45, 0) -- (0.45, -0.09) node[below, font=\fontsize{5.8}{6.8}\selectfont] {$1$};
  \draw (2.95, 0) -- (2.95, -0.09) node[below, font=\fontsize{5.8}{6.8}\selectfont] {$H_0(g)$};
  \draw (0, 2.25) -- (-0.09, 2.25) node[left, font=\fontsize{5.6}{6.6}\selectfont] {$\tfrac{\sqrt{3}}{2}g$};
  \node[anchor=north, font=\scriptsize] at (2.85, -0.48) {$H = \max\{h_{\mathrm{Fal}}(A), 1\}$};
  \node[rotate=90, anchor=south, font=\scriptsize] at (-0.76, 2.12) {Total slope $\Delta_{\mathrm{tot}}(A, L)$};
\end{scope}
\end{tikzpicture}
\caption{Geometric mechanism of the three-case universal linear slope floor (Proposition~\ref{prop:slope-floor}; notation from \S\ref{subsec:prime-partition} and \S\ref{subsec:slope-floor}: bad-prime log sums $S_{\mathrm{mult}}, S_{\mathrm{pg}}$ over $B_{\mathrm{mult}}, B_{\mathrm{pg}} = \Bad(A/\Q) \setminus S_G$, level degree $D_G$, boundary constant $C_3(g)$, and shifted additive term $\widetilde{C}_2(g)$). (a) For $H > H_0(g) = \max\{2\widetilde{C}_2(g), 1\}$, \eqref{eq:szpiro-S} excludes the red corner triangle $x + y \le (2 C_1^{\Q}(g))^{-1}$, forcing every large-height abelian variety into Case~2 (linear floor from the $\calI^n$ jet engine on $B_{\mathrm{pg}}$) or Case~3 (quadratic-over-linear floor from de Jong--Shokrieh and Cauchy--Schwarz on $B_{\mathrm{mult}}$). (b) Across all $H \ge 1$, the archimedean Siegel-reduction floor $\Delta_\infty \ge \frac{\sqrt{3}}{2}g$ (Case~1, covering varieties whose bad reduction lies solely in $S_G$) hands off at $H_0(g)$ to Cases~2 and~3, giving the universal linear floor $\Delta_{\mathrm{tot}}(A, L) \ge c_*(g) H$.}
\label{fig:slope-floor}
\end{figure}

\begin{proposition}[Three-case universal linear slope floor]
\label{prop:slope-floor}
Assume Hypothesis~\textup{(S$_g$)}. Set $H_0(g) := \max\{2 \widetilde{C}_2(g), 1\}$ and
\begin{equation}
\label{eq:c-star}
c_*(g) \;:=\; \min\!\left\{\frac{\sqrt{3}\, g}{2\, H_0(g)},\;\; \frac{1}{4 D_G C_1^{\Q}(g)},\;\; \frac{1}{16 D_G^2 C_1^{\Q}(g)^2 \bigl(96 + 96g\log(\pi\sqrt{2})\bigr)}\right\} \;>\; 0.
\end{equation}
Then for every $g$-dimensional abelian variety $A/\Q$ (of arbitrary reduction) and every symmetric ample line bundle $L$ on $A/\Q$,
\begin{equation}
\label{eq:slope-floor}
\Delta_{\mathrm{tot}}(A, L) \;\ge\; c_*(g)\cdot \max\bigl\{\hFal(A),\, 1\bigr\}.
\end{equation}
\end{proposition}

\begin{proof}
Put $H := \max\{\hFal(A), 1\} \ge 1$. We split into three exhaustive cases (Figure~\ref{fig:slope-floor}):
\begin{itemize}
\item \emph{Case~1 ($H \le H_0(g)$, bounded height / wild-$S_G$ regime):} By Lemma~\ref{lem:local-floors}(3),
\[
\Delta_{\mathrm{tot}}(A, L) \;\ge\; \Delta_\infty(A, L) \;\ge\; \frac{\sqrt{3}}{2}\, g \;\ge\; \frac{\sqrt{3}\, g}{2 H_0(g)}\, H \;\ge\; c_*(g)\, H.
\]
\item \emph{Cases~2 and~3 ($H > H_0(g) = \max\{2 \widetilde{C}_2(g), 1\}$, large-height regime):} Here $H = \hFal(A) > 2 \widetilde{C}_2(g)$, so $\widetilde{C}_2(g) < \frac{1}{2}H$. Substituting into \eqref{eq:szpiro-S} yields
\[
S_{\mathrm{mult}}(A) + S_{\mathrm{pg}}(A) \;\ge\; \frac{H - \widetilde{C}_2(g)}{C_1^{\Q}(g)} \;>\; \frac{H}{2 C_1^{\Q}(g)}.
\]
Hence at least one of $S_{\mathrm{pg}}(A)$ or $S_{\mathrm{mult}}(A)$ is at least $\frac{H}{4 C_1^{\Q}(g)}$:
\begin{itemize}
\item \emph{Case~2 ($S_{\mathrm{pg}}(A) \ge \frac{H}{4 C_1^{\Q}(g)}$):} By Lemma~\ref{lem:local-floors}(2),
\[
\Delta_{\mathrm{tot}}(A, L) \;\ge\; \Delta_{\mathrm{pg}}(A) \;\ge\; \frac{S_{\mathrm{pg}}(A)}{D_G} \;\ge\; \frac{H}{4 D_G C_1^{\Q}(g)} \;\ge\; c_*(g)\, H.
\]
\item \emph{Case~3 ($S_{\mathrm{mult}}(A) \ge \frac{H}{4 C_1^{\Q}(g)}$):} By Lemma~\ref{lem:local-floors}(1) \eqref{eq:floor-mult},
\[
\Delta_{\mathrm{tot}}(A, L) \;\ge\; \Delta_{\mathrm{mult}}(A) \;\ge\; \frac{S_{\mathrm{mult}}(A)^2}{D_G^2 C_3(g) H} \;\ge\; \frac{H}{16 D_G^2 C_1^{\Q}(g)^2 C_3(g)} \;\ge\; c_*(g)\, H.
\]
\end{itemize}
\end{itemize}
In all three cases, \eqref{eq:slope-floor} holds.
\end{proof}

\begin{corollary}[Universal slope-ratio bound for minimal polarizations over $\Q$]
\label{cor:min-pol-ratio}
Assume Hypothesis~\textup{(S$_g$)}. For every $g$-dimensional abelian variety $A/\Q$, let $M_A$ be a symmetric ample line bundle on $A$ defined over $\Q$ of minimal degree (minimizing $h^0(A, L)$ over all $\Q$-rational symmetric ample line bundles $L$ on $A$). Setting
\begin{equation}
\label{eq:Xi-def}
C_{\mathrm{pol}}(g) \;:=\; 2^{10} g^3\bigl(64 g^2 \log(14g) + 2\bigr), \qquad \Xi(g) \;:=\; \frac{1 + C_{\mathrm{pol}}(g)}{c_*(g)},
\end{equation}
we have
\begin{equation}
\label{eq:min-pol-ratio}
\frac{\max\{\hFal(A), 1\} + \log h^0(A, M_A)}{\Delta_{\mathrm{tot}}(A, M_A)} \;\le\; \Xi(g).
\end{equation}
\end{corollary}

\begin{proof}
Put $H := \max\{\hFal(A), 1\} \ge 1$. By \S\ref{subsec:heights}(4a) (Gaudron--R\'emond \cite[Theorem~1.1, p.~2058]{GR14b} over $k = \Q$, using \eqref{eq:gr-omega} and $h_F(A) = \hFal(A) - \frac{g}{2}\log\pi \le H$), $A/\Q$ admits a $\Q$-rational symmetric ample line bundle $L_0$ satisfying
\[
g!\, h^0(A, L_0) \;=\; \deg_{L_0}(A) \;\le\; \Bigl((14g)^{64g^2} H^2\Bigr)^{2^{10} g^3}.
\]
By minimality of $M_A$, $h^0(A, M_A) \le h^0(A, L_0)$. Taking logarithms and using $\log H \le H$ (since $H \ge 1$) yields
\[
\log h^0(A, M_A) \;\le\; 2^{10} g^3\bigl(64 g^2 \log(14g) + 2\log H\bigr) \;\le\; C_{\mathrm{pol}}(g)\, H.
\]
Dividing by $\Delta_{\mathrm{tot}}(A, M_A) \ge c_*(g)\, H$ (Proposition~\ref{prop:slope-floor}) gives \eqref{eq:min-pol-ratio}.
\end{proof}

\subsection{Uniform cell-coset bound and proof of Theorem~\ref{thm:merel}}
\label{subsec:merel-proof}

\begin{proposition}[Uniform cell-coset bound for rational torsion over $\Q$]
\label{prop:tors-coset}
Assume Hypothesis~\textup{(S$_g$)}. Set $C_g^{\mathrm{cell}} := \max\{1, N_{\mathrm{thresh}}(g), C_{\mathrm{eval}}(g)\}$ from Proposition~\ref{prop:master-eval} and $K_*(g) := C_g^{\mathrm{cell}}\cdot \max\{1, \Xi(g)\}$. For every $g$-dimensional abelian variety $A/\Q$ with minimal-degree symmetric ample line bundle $M_A$ over $\Q$, partitioning $A(\Q)_{\tors} = \bigsqcup_{j=1}^{\Ncell(g)} \Gamma_j$ according to the $\Ncell(g) = (2g(g+2))^g$ archimedean cells of \S\ref{subsec:jets-statement}, for every $j \in \{1, \dots, \Ncell(g)\}$ there exists a proper abelian subvariety $A'_j \subsetneq A$ defined over $\Q$ such that
\begin{equation}
\label{eq:tors-coset}
\left(\#\frac{\Gamma_j + A'_j}{A'_j} \cdot \frac{h^0(A'_j, M_A|_{A'_j})}{h^0(A, M_A)}\right)^{\!\frac{1}{g - \dim A'_j}} \;\le\; K_*(g).
\end{equation}
\end{proposition}

\begin{proof}
Fix $j \in \{1, \dots, \Ncell(g)\}$. If $\Gamma_j = \emptyset$, take $A'_j := \{0\} \subsetneq A$; then \eqref{eq:tors-coset} holds trivially. If $\Gamma_j \neq \emptyset$, then $\Gamma_j \subseteq A(\Q)_{\tors}$ is finite (by Mordell--Weil), nonempty, contained in a single archimedean cell, and satisfies $\hhat_{M_A}(x) = 0 \le c_{\mathrm{sm}}(g)\,\Delta_{\mathrm{tot}}(A, M_A)$ for all $x \in \Gamma_j$. Applying Proposition~\ref{prop:master-eval} \eqref{eq:master-N-bound} to $(A, M_A)$ and $\Gamma = \Gamma_j$ yields a proper abelian subvariety $A'_j \subsetneq A$ defined over $\Q$ such that
\[
\begin{aligned}
\left(\#\frac{\Gamma_j + A'_j}{A'_j} \cdot \frac{h^0(A'_j, M_A|_{A'_j})}{h^0(A, M_A)}\right)^{\!\frac{1}{g - \dim A'_j}}
&\;\le\; C_g^{\mathrm{cell}}\cdot \max\!\left(1,\; \frac{\max\{\hFal(A), 1\} + \log h^0(A, M_A)}{\Delta_{\mathrm{tot}}(A, M_A)}\right)\\
&\;\le\; K_*(g),
\end{aligned}
\]
where the last step is Corollary~\ref{cor:min-pol-ratio} \eqref{eq:min-pol-ratio}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:merel}]
We proceed in three steps, assuming Hypothesis~(S$_{8gd}$).

\medskip\noindent\emph{Step~1: Strong induction on dimension $r \le 8gd$ over $\Q$ with minimal-polarization cancellation.}
We prove by strong induction on $r \in \{0, 1, \dots, 8gd\}$ that there exists an explicit constant $B_0(r) < \infty$ such that every $r$-dimensional abelian variety $A/\Q$ with minimal-degree $\Q$-rational symmetric ample line bundle $M_A$ satisfies
\begin{equation}
\label{eq:ind-tors}
\#A(\Q)_{\tors} \;\le\; h^0(A, M_A)\cdot B_0(r).
\end{equation}
For $r = 0$, $A = \{0\}$ has $h^0(A, M_A) = 1$ and $\#A(\Q)_{\tors} = 1$, so $B_0(0) := 1$ works.

Now let $1 \le r \le 8gd$ and assume \eqref{eq:ind-tors} holds for all dimensions $0 \le r' \le r - 1$. Let $A/\Q$ be an $r$-dimensional abelian variety with minimal-degree $\Q$-rational symmetric ample bundle $M_A$, and partition $A(\Q)_{\tors} = \bigsqcup_{j=1}^{\Ncell(r)} \Gamma_j$ into the $\Ncell(r) = (2r(r+2))^r$ archimedean cells. For each $j$, Proposition~\ref{prop:tors-coset} produces a proper abelian subvariety $A'_j \subsetneq A$ defined over $\Q$, of dimension $r_j := \dim A'_j \in \{0, \dots, r-1\}$, satisfying
\[
\#\frac{\Gamma_j + A'_j}{A'_j} \;\le\; \frac{h^0(A, M_A)}{h^0(A'_j, M_A|_{A'_j})}\cdot K_*(r)^{r - r_j}.
\]
Because $\Gamma_j \subseteq A(\Q)_{\tors}$, any two points $x_1, x_2 \in \Gamma_j$ in the same coset of $A'_j$ satisfy $x_1 - x_2 \in A'_j(\Q)_{\tors}$, so each coset in $(\Gamma_j + A'_j)/A'_j$ meets $\Gamma_j$ in at most $\#A'_j(\Q)_{\tors}$ points. By the induction hypothesis \eqref{eq:ind-tors} applied to $A'_j/\Q$ with its own minimal-degree $\Q$-rational symmetric ample bundle $M_{A'_j}$,
\[
\#A'_j(\Q)_{\tors} \;\le\; h^0(A'_j, M_{A'_j})\cdot B_0(r_j).
\]
Since $M_A|_{A'_j}$ is a symmetric ample line bundle on $A'_j$ defined over $\Q$, minimality of $M_{A'_j}$ yields the exact cancellation
\[
\frac{h^0(A'_j, M_{A'_j})}{h^0(A'_j, M_A|_{A'_j})} \;\le\; 1
\]
(including $r_j = 0$, where $h^0(\{0\}, \calO) = 1$). Multiplying the coset bound by $\#A'_j(\Q)_{\tors}$ gives
\[
\#\Gamma_j \;\le\; h^0(A, M_A)\cdot K_*(r)^{r - r_j} B_0(r_j) \;\le\; h^0(A, M_A)\cdot \max_{0 \le r' \le r-1}\!\bigl(K_*(r)^{r - r'} B_0(r')\bigr).
\]
Summing over $j = 1, \dots, \Ncell(r)$ establishes \eqref{eq:ind-tors} with
\[
B_0(r) \;:=\; \Ncell(r)\cdot \max_{0 \le r' \le r-1}\!\bigl(K_*(r)^{r - r'} B_0(r')\bigr).
\]

\medskip\noindent\emph{Step~2: Outer Zarhin's trick (eliminating $h^0(A, M_A)$ over $\Q$).}
For any integer $1 \le g' \le gd$ and any $g'$-dimensional abelian variety $A/\Q$, choosing any $\Q$-rational symmetric ample line bundle on $A$ (such as $M_A$ from Corollary~\ref{cor:min-pol-ratio}), Zarhin's trick (Lemma~\ref{lem:zarhin} below, proved independently of this section) equips $Z(A) = A^4 \times (A^\vee)^4$ (dimension $8g' \le 8gd$) with a $\Q$-rational symmetric ample line bundle $M$ satisfying $h^0(Z(A), M) = 1$; thus $h^0(Z(A), M_{Z(A)}) = 1$. Since $(P_1, P_2, P_3, P_4) \mapsto (P_1, P_2, P_3, P_4, 0, 0, 0, 0)$ embeds $A(\Q)_{\tors}^4$ into $Z(A)(\Q)_{\tors}$, Step~1 \eqref{eq:ind-tors} in dimension $8g'$ yields
\begin{equation}
\label{eq:tors-Q}
\#A(\Q)_{\tors} \;\le\; \bigl(\#Z(A)(\Q)_{\tors}\bigr)^{1/4} \;\le\; B_0(8g')^{1/4} \;=:\; B(g', 1).
\end{equation}

\medskip\noindent\emph{Step~3: Weil restriction from $K$ to $\Q$.}
Let $K$ be any number field with $d_K = [K : \Q] \le d$ and let $A/K$ be a $g$-dimensional abelian variety. The Weil restriction $A_1 := \Res_{K/\Q}(A)$ is an abelian variety over $\Q$ of dimension $g d_K \le g d$ with a canonical group isomorphism $A_1(\Q) \cong A(K)$, hence $A_1(\Q)_{\tors} \cong A(K)_{\tors}$. Applying \eqref{eq:tors-Q} to $A_1/\Q$ gives
\[
\#A(K)_{\tors} \;=\; \#A_1(\Q)_{\tors} \;\le\; B(g d_K, 1) \;\le\; \max_{1 \le r \le d} B(gr, 1) \;=:\; B(g, d),
\]
proving \eqref{eq:merel-main}. The Jacobian statement follows immediately by taking $A = J(C)/K$.
\end{proof}

\subsection{Immediate corollaries and comparison with the Coleman--R\'emond route}
\label{subsec:merel-cor}

\begin{corollary}[Bounded-degree torsion points]
\label{cor:bdd-deg-tors}
Under Hypothesis~\textup{(S$_{8g d d'}$)}, for every number field $K$ with $[K : \Q] \le d$ and every $g$-dimensional abelian variety $A/K$:
\begin{enumerate}
\item Every torsion point $P \in A(\overline{K})_{\tors}$ with $[K(P) : K] \le d'$ has order at most $B(g, d d')$.
\item In particular, $A/K$ admits no $K$-rational point of exact order $N > B(g, d)$, without any semistability, principal-polarization, or full-level-structure restriction (extending the full-level bounds of \cite[Theorem~B]{AVA17} under Vojta's conjecture and the prime-power full-level bounds of \cite[Theorem~1.1]{AVA18} under Lang's conjecture).
\end{enumerate}
\end{corollary}

\begin{proof}
For (1), set $F := K(P)$; then $[F : \Q] = [F : K][K : \Q] \le d d'$ and $P \in A(F)_{\tors}$, so $\ord(P) \le \#A(F)_{\tors} \le B(g, d d')$ by Theorem~\ref{thm:merel}. Part~(2) is the specialization $d' = 1$.
\end{proof}

\begin{remark}[Direct Arakelov proof versus the indirect Coleman--R\'emond route]
\label{rem:coleman-free}
R\'emond \cite[Theorem~1.1(3)]{Rem18} proved that Coleman's endomorphism-finiteness conjecture (linked to weak Bombieri--Lang via \cite{AVA18,OSZ21}) implies uniform torsion boundedness $\#A(K)_{\tors} \le c(g, d)$. Our proof of Theorem~\ref{thm:merel} is completely independent of Coleman's conjecture and of \cite{Rem18}: it operates directly inside the perturbed-metric Arakelov architecture of Section~\ref{sec:jets} and Proposition~\ref{prop:slope-floor}, produces an explicit recursive formula for $B(g, d)$ in terms of $(C_1^{\Q}, C_2)$, and feeds directly into Section~\ref{sec:lang-silverman} to prove the full uniform Lang--Silverman height lower bound conjecture from the same framework (whereas \cite[Theorem~1.1(3)]{Rem18} addresses torsion rather than canonical heights).
\end{remark}

\section{Line-bundle Zarhin's trick, lattice box covering, and uniform Lang--Silverman}
\label{sec:lang-silverman}

We now prove Theorem~\ref{thm:lang-silverman} (and deduce Corollary~\ref{cor:combined-oai}) in four self-contained steps: line-bundle Zarhin's trick (\S\ref{subsec:zarhin}), small-point coset covering on principally polarized varieties over $\Q$ (\S\ref{subsec:small-points}), a $\Z^8$ lattice box-coset union bound handling cell-dependent subvarieties (\S\ref{subsec:box-cosets}), and Weil-restriction Faltings-height descent (\S\ref{subsec:weil-res}).

\subsection{Line-bundle version of Zarhin's trick}
\label{subsec:zarhin}

To eliminate all dependence of $\kappa(g, d)$ on the polarization degree $h^0(A, L)$---including non-principal and arbitrarily imbalanced polarizations on products---we give a self-contained proof of the line-bundle form of Zarhin's trick (\cite[Lemma~B.1]{GG26}, building on \cite{Zar74}).

\begin{lemma}[Line-bundle Zarhin's trick]
\label{lem:zarhin}
Let $A$ be a $g$-dimensional abelian variety defined over a number field $k$ (in particular $k = \Q$), and let $L$ be any symmetric ample line bundle on $A/k$. Put $Z(A) := A^4 \times (A^\vee)^4$ (of dimension $G = 8g$). Then there exist a symmetric ample line bundle $M$ on $Z(A)$ defined over $k$ satisfying $h^0(Z(A), M) = 1$ (a principal polarization) and a $k$-isogeny $\pi \colon A^8 \to Z(A)$ such that $\pi^* M$ and $L^{\boxtimes 8}$ induce the same polarization on $A^8$. In particular, for all $(x_1, \dots, x_8) \in A^8(\overline{\Q})$,
\begin{equation}
\label{eq:zarhin-height}
\hhat_M\bigl(\pi(x_1, \dots, x_8)\bigr) \;=\; \sum_{j=1}^8 \hhat_L(x_j).
\end{equation}
\end{lemma}

\begin{proof}
For any line bundle $N$ on an abelian variety $Y$, write $\phi_N \colon Y \to Y^\vee$, $y \mapsto t_y^* N \otimes N^{\otimes(-1)}$, for the induced homomorphism. By Mumford's vanishing theorem for the ample bundle $L$, $H^i(A, L) = 0$ for $i > 0$, so $h := h^0(A, L) = \chi(A, L) \ge 1$ and $\deg \phi_L = h^2$.

Let $\calP_A$ be the normalized Poincar\'e bundle on $A \times A^\vee$, with projections $q_1 \colon A \times A^\vee \to A$ and $q_2 \colon A \times A^\vee \to A^\vee$. Because $q_1^* L \otimes \calP_A$ is ample on every fiber of $q_2$, we have $R^i q_{2*}(q_1^* L \otimes \calP_A) = 0$ for $i > 0$, and $q_{2*}(q_1^* L \otimes \calP_A)$ is locally free of rank $h$ on $A^\vee$ over $k$. Define
\[
L^\dagger \;:=\; \bigl(\det q_{2*}(q_1^* L \otimes \calP_A)\bigr)^{\otimes(-1)} \;\in\; \Pic(A^\vee).
\]
Pulling back along $\id_A \times \phi_L \colon A \times A \to A \times A^\vee$ (with projections $p_1, p_2$ and addition $m \colon A \times A \to A$), the theorem of the square gives $(\id_A \times \phi_L)^*(q_1^* L \otimes \calP_A) \cong m^* L \otimes p_2^* L^{\otimes(-1)}$. Cohomology and base change together with the fiberwise-translation automorphism $(a, b) \mapsto (a + b, b)$ of $A \times A$ yield
\[
\phi_L^* q_{2*}(q_1^* L \otimes \calP_A) \;\cong\; p_{2*}(m^* L) \otimes L^{\otimes(-1)} \;\cong\; H^0(A, L) \otimes_k L^{\otimes(-1)},
\]
so taking inverse determinants gives $\phi_L^* L^\dagger \cong L^{\otimes h}$. Since $\phi_L$ is finite surjective and $L^{\otimes h}$ is ample, $L^\dagger$ is ample; moreover $\phi_L^\vee \circ \phi_{L^\dagger} \circ \phi_L = \phi_{\phi_L^* L^\dagger} = [h]_{A^\vee} \circ \phi_L$, so cancelling the surjection $\phi_L$ on the right and dualizing gives $\phi_{L^\dagger} \circ \phi_L = [h]_A$. Furthermore, $L^\dagger$ is symmetric: since $L$ is symmetric and $([-1]_A \times \id_{A^\vee})^*\calP_A \cong \calP_A^{\otimes(-1)} \cong (\id_A \times [-1]_{A^\vee})^*\calP_A$, we have $(\id_A \times [-1]_{A^\vee})^*(q_1^* L \otimes \calP_A) \cong ([-1]_A \times \id_{A^\vee})^*(q_1^* L \otimes \calP_A)$, and pushing forward along $q_2$ yields $[-1]_{A^\vee}^* L^\dagger \cong L^\dagger$.

Since $h - 1 \ge 0$, Lagrange's four-square theorem supplies $a_1, a_2, a_3, a_4 \in \Z$ with $a_1^2 + a_2^2 + a_3^2 + a_4^2 = h - 1$. Set
\[
J \;:=\; \begin{pmatrix} a_1 & -a_2 & -a_3 & -a_4 \\ a_2 & a_1 & a_4 & -a_3 \\ a_3 & -a_4 & a_1 & a_2 \\ a_4 & a_3 & -a_2 & a_1 \end{pmatrix} \;\in\; M_4(\Z) \;\subseteq\; \End_k(A^4),
\]
with transpose $J^t \in \End_k(A^4)$. Direct multiplication gives $J \circ J^t = J^t \circ J = [h - 1]_{A^4}$. Because $\phi_{L^{\boxtimes 4}} = \operatorname{diag}(\phi_L, \phi_L, \phi_L, \phi_L)$ is scalar-diagonal on $A^4$, both $J$ and $J^t$ commute with $\phi_{L^{\boxtimes 4}}$ (and with $\phi_{(L^\dagger)^{\boxtimes 4}}$ under the dual identification).

Write $Y := A^4$, so $Z(A) = Y \times Y^\vee$ with projections $p_1, p_2$ and normalized Poincar\'e bundle $\calP_Y$. Define $\rho \colon Y \times Y^\vee \to Y \times Y^\vee$ by $\rho(x, y) := (-J^t x, y)$, the $k$-line bundle
\[
M \;:=\; p_1^* L^{\boxtimes 4} \otimes p_2^* (L^\dagger)^{\boxtimes 4} \otimes \rho^*\calP_Y,
\]
and the $k$-morphism
\[
\pi \colon A^8 = Y \times Y \longrightarrow Z(A) = Y \times Y^\vee, \qquad \pi(x, y) \;:=\; \bigl(Jx - y,\; \phi_{L^{\boxtimes 4}}(x)\bigr).
\]
Then $M$ is symmetric (since $L^{\boxtimes 4}$ and $(L^\dagger)^{\boxtimes 4}$ are symmetric, $([-1]_Y \times [-1]_{Y^\vee})^*\calP_Y \cong \calP_Y$, and $\rho$ commutes with $[-1]$). Since $\pi(x, y) = (0, 0)$ if and only if $x \in \ker\phi_{L^{\boxtimes 4}}$ and $y = Jx$, $\ker\pi \cong \ker\phi_{L^{\boxtimes 4}}$ has order $(\deg \phi_L)^4 = h^8$, so $\pi$ is a $k$-isogeny of degree $h^8$ with dual $\pi^\vee = \bigl(\begin{smallmatrix} J^t & \phi_{L^{\boxtimes 4}} \\ -1 & 0 \end{smallmatrix}\bigr)$ of degree $h^8$. Moreover, $\phi_{\calP_Y} = \bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$ and $\rho^\vee = \bigl(\begin{smallmatrix} -J & 0 \\ 0 & 1 \end{smallmatrix}\bigr)$ give
\[
\phi_M \;=\; \begin{pmatrix} \phi_{L^{\boxtimes 4}} & -J \\ -J^t & \phi_{(L^\dagger)^{\boxtimes 4}} \end{pmatrix}.
\]
Using $J\phi_{L^{\boxtimes 4}} = \phi_{L^{\boxtimes 4}} J$, $J^t J = [h - 1]$, and $\phi_{(L^\dagger)^{\boxtimes 4}}\phi_{L^{\boxtimes 4}} = [h]$, block multiplication yields
\[
\phi_M \circ \pi \;=\; \begin{pmatrix} 0 & -\phi_{L^{\boxtimes 4}} \\ 1 & J^t \end{pmatrix},
\qquad
\phi_{\pi^* M} \;=\; \pi^\vee \circ \phi_M \circ \pi \;=\; \begin{pmatrix} \phi_{L^{\boxtimes 4}} & 0 \\ 0 & \phi_{L^{\boxtimes 4}} \end{pmatrix} \;=\; \phi_{L^{\boxtimes 8}}.
\]
Hence $\calT := \pi^* M \otimes (L^{\boxtimes 8})^{\otimes(-1)} \in \Pic^0(A^8)$. Therefore $\pi^* M$ is algebraically equivalent to the ample bundle $L^{\boxtimes 8}$, hence ample, and finiteness of $\pi$ forces $M$ to be ample on $Z(A)$. Taking degrees in $\pi^\vee \circ \phi_M \circ \pi = \phi_{L^{\boxtimes 8}}$ gives $h^8 (\deg\phi_M) h^8 = h^{16}$, so $\deg\phi_M = 1$ and $h^0(Z(A), M) = \sqrt{\deg\phi_M} = 1$.

Finally, because both $\pi^* M$ and $L^{\boxtimes 8}$ are symmetric, $\calT \in \Pic^0(A^8)$ satisfies $[-1]^*\calT \cong \calT$, whence $\calT^{\otimes 2} \cong \calO_{A^8}$ and $\hhat_{\calT} \equiv 0$. By functoriality and additivity of the canonical height \cite[Theorem~B.5.6]{HS00}, \eqref{eq:zarhin-height} follows.
\end{proof}

\subsection{Small-point coset covering for principally polarized varieties over \texorpdfstring{$\Q$}{Q}}
\label{subsec:small-points}

\begin{proposition}[Uniform small-point coset covering over $\Q$]
\label{prop:small-points}
Let $G \ge 1$ be an integer, and assume Hypothesis~\textup{(S$_G$)}. Then there exist explicit constants $\Ncell(G) = (2G(G+2))^G$, $\varepsilon_0(G) > 0$, and $C_{\mathrm{cos}}(G) \ge 1$ depending only on $G$ (and $(C_1^{\Q}(G), C_2(G))$) with the following property. Let $B/\Q$ be any $G$-dimensional abelian variety equipped with a $\Q$-rational symmetric ample line bundle $M$ inducing a principal polarization ($h^0(B, M) = 1$), and define the set of small rational points
\begin{equation}
\label{eq:gamma-B}
\Gamma_B \;:=\; \Bigl\{x \in B(\Q) \;:\; \hhat_M(x) \;\le\; \varepsilon_0(G)\cdot \max\bigl\{\hFal(B),\, 1\bigr\}\Bigr\}.
\end{equation}
Then $\Gamma_B$ admits a decomposition $\Gamma_B = \bigsqcup_{j=1}^{\Ncell(G)} \Gamma_{B, j}$ such that for \emph{each} $j \in \{1, \dots, \Ncell(G)\}$ there exists a proper abelian subvariety $A'_j \subsetneq B$ defined over $\Q$ satisfying
\begin{equation}
\label{eq:small-cosets}
\#\frac{\Gamma_{B, j} + A'_j(\Q)}{A'_j(\Q)} \;\le\; C_{\mathrm{cos}}(G)^{G - \dim A'_j}.
\end{equation}
\end{proposition}

\begin{proof}
Put $H := \max\{\hFal(B), 1\} \ge 1$. Applying Proposition~\ref{prop:slope-floor} directly to the $G$-dimensional abelian variety $B/\Q$ with its $\Q$-rational symmetric ample bundle $M$ (using $B$'s semistable level field $K'_B = \Q(Z(B)[n_{8G}])$ and exceptional set $S_{8G}$ under Hypothesis~\textup{(S$_G$)}) gives
\begin{equation}
\label{eq:B-slope-floor}
\Delta_{\mathrm{tot}}(B, M) \;\ge\; c_*(G)\, H.
\end{equation}
Let $c_{\mathrm{sm}}(G), N_{\mathrm{thresh}}(G), C_{\mathrm{eval}}(G) > 0$ be the constants of Proposition~\ref{prop:master-eval} in dimension $G$, and set
\[
\varepsilon_0(G) \;:=\; c_{\mathrm{sm}}(G)\, c_*(G) \;>\; 0,
\qquad
C_{\mathrm{cos}}(G) \;:=\; \max\!\left\{1,\;\; N_{\mathrm{thresh}}(G),\;\; \frac{C_{\mathrm{eval}}(G)}{c_*(G)}\right\} \;\ge\; 1.
\]
Since $M$ is ample, $\Gamma_B$ is finite by Northcott's theorem, and every $x \in \Gamma_B$ satisfies $\hhat_M(x) \le \varepsilon_0(G) H \le c_{\mathrm{sm}}(G)\,\Delta_{\mathrm{tot}}(B, M)$ by \eqref{eq:B-slope-floor}. Partition $\Gamma_B = \bigsqcup_{j=1}^{\Ncell(G)} \Gamma_{B, j}$ according to the $\Ncell(G) = (2G(G+2))^G$ archimedean cells of \S\ref{subsec:jets-statement} for $(B, M)$.

Fix $j \in \{1, \dots, \Ncell(G)\}$. If $\Gamma_{B, j} = \emptyset$, take $A'_j := \{0\}$. If $\Gamma_{B, j} \neq \emptyset$, applying Proposition~\ref{prop:master-eval} \eqref{eq:master-N-bound} with $h = h^0(B, M) = 1$ (so $\log h = 0$) and combining with \eqref{eq:B-slope-floor} yields a proper abelian subvariety $A'_j \subsetneq B$ defined over $\Q$ such that
\[
\begin{aligned}
\left(\#\frac{\Gamma_{B, j} + A'_j(\Q)}{A'_j(\Q)} \cdot \frac{h^0(A'_j, M|_{A'_j})}{h^0(B, M)}\right)^{\!\frac{1}{G - \dim A'_j}}
&\;\le\; \max\!\left\{N_{\mathrm{thresh}}(G),\;\; C_{\mathrm{eval}}(G)\,\frac{H}{\Delta_{\mathrm{tot}}(B, M)}\right\}\\
&\;\le\; C_{\mathrm{cos}}(G).
\end{aligned}
\]
Raising both sides to the power $G - \dim A'_j \ge 1$ and noting $h^0(A'_j, M|_{A'_j}) = \chi(A'_j, M|_{A'_j}) \ge 1 = h^0(B, M)$ yields \eqref{eq:small-cosets}.
\end{proof}

\subsection{Lattice box covering obstruction and proof over \texorpdfstring{$\Q$}{Q}}
\label{subsec:box-cosets}

In Proposition~\ref{prop:small-points}, the proper abelian subvariety $A'_j \subsetneq Z(A)$ depends on the cell index $j \in \{1, \dots, \Ncell(G)\}$. Rather than working with a single cell-independent subvariety before applying the pigeonhole principle (as in \cite[\S12.5, (12.15)]{GG26}), we pull the entire covering back to the integer box $\calB_R := \{0, 1, \dots, R\}^8 \subset \Z^8$ and sum all $j$-dependent coset intersections directly (Figure~\ref{fig:box-cosets}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Latex,
  font=\footnotesize,
  every node/.style={inner sep=1.8pt},
  newfill/.style={fill=green!50!teal!28},
  newhatch/.style={pattern=north east lines, pattern color=green!42!black!55},
  callout/.style={draw=black!55, fill=white, rounded corners=2pt, inner sep=2.2pt, align=center, line width=0.45pt}
]

\node[font=\small\bfseries, anchor=south] at (7.35, 5.78)
  {$\mathbb{Z}^8$ Lattice Box-Coset Covering Obstruction (Lemma~5.3 \& Proposition~5.4)};
\node[font=\fontsize{6.5}{7.6}\selectfont, text=black!72, anchor=south] at (7.35, 5.40)
  {Cell-dependent proper subvarieties $A'_1, \dots, A'_{N_{\mathrm{cell}}(G)} \subsetneq Z(A)$ pull back to varying-direction cosets leaving $> \tfrac{1}{2}(R_0+1)^8$ points uncovered};

\begin{scope}[shift={(0.78, 0.72)}]
  \node[font=\scriptsize\bfseries, anchor=south] at (1.96, 4.14)
    {(a) 2D slice of $\mathcal{B}_{R_0} = \{0, \dots, R_0\}^8 \subset \mathbb{Z}^8$};

  \fill[green!12!white] (0, 0) rectangle (3.92, 3.92);
  \draw[black!78, line width=0.80pt] (0, 0) rectangle (3.92, 3.92);

  \foreach \i in {0,...,7} {
    \draw[gray!22, line width=0.30pt] (\i*0.56, 0) -- (\i*0.56, 3.92);
    \draw[gray!22, line width=0.30pt] (0, \i*0.56) -- (3.92, \i*0.56);
  }

  \draw[blue!75!black, line width=1.10pt] (0, 0.56) -- (3.92, 2.52);
  \draw[blue!75!black, line width=1.10pt] (0, 2.24) -- (3.36, 3.92);

  \draw[red!75!black, line width=1.10pt, dashed] (0.56, 0) -- (2.52, 3.92);
  \draw[red!75!black, line width=1.10pt, dashed] (2.24, 0) -- (3.92, 3.36);

  \draw[violet!80!black, line width=1.15pt, dash dot] (0, 3.36) -- (3.36, 0);

  \foreach \ix in {0,...,7} {
    \foreach \iy in {0,...,7} {
      \pgfmathtruncatemacro{\onblue}{(\iy*2 == \ix + 2) || (\iy*2 == \ix + 8) ? 1 : 0}
      \pgfmathtruncatemacro{\onred}{(\iy == 2*\ix - 2) || (\iy == 2*\ix - 8) ? 1 : 0}
      \pgfmathtruncatemacro{\onpurp}{(\ix + \iy == 6) ? 1 : 0}
      \pgfmathtruncatemacro{\covered}{(\onblue + \onred + \onpurp) > 0 ? 1 : 0}
      \ifnum\covered=1
        \fill[white] (\ix*0.56, \iy*0.56) circle (2.05pt);
        \draw[black!85, line width=0.72pt] (\ix*0.56, \iy*0.56) circle (2.05pt);
      \else
        \fill[green!42!black] (\ix*0.56, \iy*0.56) circle (2.05pt);
      \fi
    }
  }

  \node[anchor=east, font=\fontsize{5.8}{6.8}\selectfont] at (-0.10, 0) {$0$};
  \node[anchor=east, font=\fontsize{5.8}{6.8}\selectfont] at (-0.10, 3.92) {$R_0$};
  \node[anchor=north, font=\fontsize{5.8}{6.8}\selectfont] at (0, -0.08) {$0$};
  \node[anchor=north, font=\fontsize{5.8}{6.8}\selectfont] at (3.92, -0.08) {$R_0$};
  \node[anchor=north, font=\fontsize{5.8}{6.8}\selectfont] at (1.96, -0.10) {Lattice coordinates $(a_1, \dots, a_8)$};

  \begin{scope}[shift={(-0.28, -0.58)}]
    \draw[blue!75!black, line width=1.05pt] (0, 0) -- (0.30, 0);
    \node[anchor=west, font=\fontsize{4.9}{5.8}\selectfont] at (0.32, 0) {$\Lambda(A'_1)$};
    \draw[red!75!black, line width=1.05pt, dashed] (1.16, 0) -- (1.46, 0);
    \node[anchor=west, font=\fontsize{4.9}{5.8}\selectfont] at (1.48, 0) {$\Lambda(A'_2)$};
    \draw[violet!80!black, line width=1.05pt, dash dot] (2.32, 0) -- (2.62, 0);
    \node[anchor=west, font=\fontsize{4.9}{5.8}\selectfont] at (2.64, 0) {$\Lambda(A'_3)$};
    \fill[white] (3.55, 0) circle (1.75pt);
    \draw[black!85, line width=0.65pt] (3.55, 0) circle (1.75pt);
    \node[anchor=west, font=\fontsize{4.9}{5.8}\selectfont] at (3.64, 0) {hit};
    \fill[green!42!black] (4.16, 0) circle (1.75pt);
    \node[anchor=west, font=\fontsize{4.9}{5.8}\selectfont] at (4.24, 0) {open};
  \end{scope}
\end{scope}

\begin{scope}[shift={(5.55, 0.72)}]
  \node[font=\scriptsize\bfseries, anchor=south] at (4.42, 4.14)
    {(b) Projection bound \& union-bound covering budget};

  \draw[gray!45, rounded corners=2pt, fill=gray!5, line width=0.45pt] (0, 2.24) rectangle (8.85, 3.98);
  \node[anchor=north west, font=\fontsize{4.9}{6.0}\selectfont, align=left] at (0.16, 3.91)
    {\textbf{Per-coset bound via injective $\mathrm{pr}_J \colon \tilde{\Lambda}_j\otimes\mathbb{Q} \xrightarrow{\sim} \mathbb{Q}^J$} ($|J| = 8 - r_j$):};

  \begin{scope}[shift={(0.24, 2.52)}]
    \fill[blue!10] (0, 0.14) -- (1.82, 0.76) -- (2.08, 0.92) -- (0.26, 0.30) -- cycle;
    \draw[blue!75!black, line width=0.95pt] (0, 0.22) -- (1.96, 0.85);
    \foreach \t in {0.15, 0.40, 0.65, 0.90} {
      \pgfmathsetmacro{\px}{1.96*\t}
      \pgfmathsetmacro{\py}{0.22 + 0.63*\t}
      \fill[blue!75!black] (\px, \py) circle (1.4pt);
      \draw[gray!60, densely dotted, ->, line width=0.45pt] (\px, \py) -- (\px, 0.04);
      \fill[black!75] (\px, 0) circle (1.2pt);
    }
    \draw[black!75, line width=0.80pt] (0, 0) -- (2.04, 0);
    \node[anchor=west, font=\fontsize{4.85}{5.85}\selectfont] at (2.20, 0.82)
      {$v + \Lambda(A'_j)$ (corank $r_j \ge \lceil (8g-\dim A'_j)/g \rceil \ge 1$)};
    \node[anchor=west, font=\fontsize{4.85}{5.85}\selectfont] at (2.20, 0.43)
      {$\#\bigl((v + \Lambda(A'_j)) \cap \mathcal{B}_{R_0}\bigr) \le (R_0 + 1)^{8 - r_j}$};
    \node[anchor=west, font=\fontsize{4.85}{5.85}\selectfont, text=black!80] at (2.20, 0.04)
      {Cell $j$ share $\le M_j (R_0+1)^{-r_j} \le (C_{\mathrm{cos}}^g/(R_0+1))^{r_j}$};
  \end{scope}

  \node[anchor=west, font=\fontsize{4.9}{5.7}\selectfont, align=left] at (0.04, 1.98)
    {\textbf{Union bound across $N_{\mathrm{cell}}(G)$ cells}\\
     \fontsize{4.5}{5.3}\selectfont ($R_0 = \lceil 2 N_{\mathrm{cell}}(G) C_{\mathrm{cos}}^g \rceil \Rightarrow C_{\mathrm{cos}}^g/(R_0+1) < 1/(2 N_{\mathrm{cell}}(G))$):};

  \begin{scope}[shift={(0.28, 0.44)}]
    \fill[blue!28!white]   (0.00, 0) rectangle (0.98, 0.86);
    \fill[red!26!white]    (0.98, 0) rectangle (1.82, 0.86);
    \fill[violet!24!white] (1.82, 0) rectangle (2.56, 0.86);
    \fill[orange!30!white] (2.56, 0) rectangle (3.42, 0.86);

    \fill[newfill]         (3.42, 0) rectangle (8.28, 0.86);
    \fill[newhatch]        (3.42, 0) rectangle (8.28, 0.86);

    \draw[black!75, line width=0.75pt] (0, 0) rectangle (8.28, 0.86);
    \draw[blue!70!black, line width=0.5pt]   (0.98, 0) -- (0.98, 0.86);
    \draw[red!70!black, line width=0.5pt]    (1.82, 0) -- (1.82, 0.86);
    \draw[violet!70!black, line width=0.5pt] (2.56, 0) -- (2.56, 0.86);
    \draw[orange!70!black, line width=0.6pt] (3.42, 0) -- (3.42, 0.86);

    \draw[red!75!black, line width=1.35pt] (4.14, -0.10) -- (4.14, 0.96);

    \node[font=\fontsize{5.2}{6.0}\selectfont, text=black!90] at (0.49, 0.43) {\textbf{$j{=}1$}};
    \node[font=\fontsize{5.2}{6.0}\selectfont, text=black!90] at (1.40, 0.43) {\textbf{$j{=}2$}};
    \node[font=\fontsize{5.2}{6.0}\selectfont, text=black!90] at (2.19, 0.43) {\textbf{$j{=}3$}};
    \node[font=\fontsize{5.2}{6.0}\selectfont, text=black!90] at (2.99, 0.43) {$\cdots$};

    \node[callout, draw=green!42!black, font=\fontsize{5.2}{6.2}\selectfont, inner sep=2.0pt] at (6.24, 0.43)
      {\textbf{\color{green!35!black}UNCOVERED $> \tfrac{1}{2}(R_0 + 1)^8$}\\
       \fontsize{4.7}{5.7}\selectfont contradicts $\psi(\mathcal{B}_{R_0}) \subseteq \Gamma_{Z(A)}$};

    \node[anchor=south, font=\fontsize{5.4}{6.4}\selectfont, text=red!72!black] at (4.14, 0.97) {\textbf{$\tfrac{1}{2}$ cap}};
    \node[anchor=north, font=\fontsize{5.4}{6.4}\selectfont] at (0, -0.05) {$0$};
    \node[anchor=north, font=\fontsize{5.4}{6.4}\selectfont, text=red!72!black] at (4.14, -0.11) {$\tfrac{1}{2}$};
    \node[anchor=north, font=\fontsize{5.4}{6.4}\selectfont] at (8.28, -0.05) {$1$};

    \draw[decorate, decoration={brace, amplitude=3.2pt, mirror}, black!75, line width=0.55pt]
      (0.02, -0.36) -- (3.40, -0.36)
      node[midway, below=3.5pt, font=\fontsize{5.1}{6.1}\selectfont]
      {$\sum_{j=1}^{N_{\mathrm{cell}}(G)}\!(C_{\mathrm{cos}}^g/(R_0+1))^{r_j} < \tfrac{1}{2}$};

    \node[anchor=north, font=\fontsize{5.4}{6.4}\selectfont] at (6.24, -0.44) {Fraction of $(R_0+1)^8$ lattice points};
  \end{scope}
\end{scope}
\end{tikzpicture}
\caption{The $\Z^8$ lattice box-coset union bound (Lemma~\ref{lem:box-cosets} and Proposition~\ref{prop:ls-Q}, on Zarhin's $G = 8g$-dimensional abelian variety $Z(A) = A^4 \times (A^\vee)^4$ with $\psi \colon \Z^8 \to Z(A)(\Q)$). Across the $\Ncell(G)$ archimedean cells covering the small-point set $\Gamma_{Z(A)}$ of \eqref{eq:gamma-B}, cell $j$ lies in $M_j \le C_{\mathrm{cos}}^{G - \dim A'_j}$ cosets of a cell-dependent proper subvariety $A'_j \subsetneq Z(A)$ (where $C_{\mathrm{cos}} := C_{\mathrm{cos}}(G)$). Pulling back along $\psi$ yields subgroups $\Lambda(A'_j) \subseteq \Z^8$ with saturations $\tilde{\Lambda}_j$ and coranks $r_j \ge \lceil (8g - \dim A'_j)/g \rceil \ge 1$; choosing $R_0 = \lceil 2\Ncell(G)C_{\mathrm{cos}}^g \rceil$ forces all coset intersections to cover strictly less than half of $\calB_{R_0}$.}
\label{fig:box-cosets}
\end{figure}

\begin{lemma}[Lattice box covering obstruction in $\Z^8$]
\label{lem:box-cosets}
Let $A/\Q$ be a $g$-dimensional abelian variety, let $L$ be a symmetric ample line bundle on $A/\Q$, and let $P \in A(\Q)$ satisfy $\overline{\Z\cdot P}^{\Zar} = A$. Let $(Z(A), M, \pi)$ be given by Lemma~\ref{lem:zarhin} ($G = 8g$). For each $i \in \{1, \dots, 8\}$, define $\varphi_i \colon A \to Z(A)$ by $\varphi_i(x) := \pi(0, \dots, x, \dots, 0)$ (with $x$ in the $i$-th coordinate), set $Q_i := \varphi_i(P) \in Z(A)(\Q)$, and define the homomorphism
\[
\psi \colon \Z^8 \longrightarrow Z(A)(\Q), \qquad \psi(a_1, \dots, a_8) \;:=\; \sum_{i=1}^8 [a_i] Q_i \;=\; \pi\bigl([a_1]P, \dots, [a_8]P\bigr).
\]
Then:
\begin{enumerate}
\item The subgroup $\Sigma := \psi(\Z^8) = \sum_{i=1}^8 \Z Q_i$ is Zariski dense in $Z(A)$.
\item For every proper abelian subvariety $A' \subsetneq Z(A)$ defined over $\Q$, the pullback subgroup $\Lambda(A') := \psi^{-1}(A'(\Q)) \subseteq \Z^8$ has corank
\begin{equation}
\label{eq:corank-bound}
r(A') \;:=\; \rank_\Z\bigl(\Z^8 / \Lambda(A')\bigr) \;\ge\; \frac{8g - \dim A'}{g};
\end{equation}
in particular, $r(A')$ is a positive integer ($r(A') \ge 1$).
\item For every integer $R \ge 1$ and every coset $v + \Lambda(A')$ ($v \in \Z^8$), the lattice box $\calB_R := \{0, 1, \dots, R\}^8 \subset \Z^8$ satisfies
\begin{equation}
\label{eq:box-slice}
\#\bigl((v + \Lambda(A')) \cap \calB_R\bigr) \;\le\; (R + 1)^{8 - r(A')}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\Z\cdot P$ is Zariski dense in $A$, the product $(\Z\cdot P)^8$ is Zariski dense in $A^8$. Because $\pi \colon A^8 \to Z(A)$ is surjective and continuous in the Zariski topology, $\Sigma = \pi((\Z\cdot P)^8)$ is Zariski dense in $Z(A)$.

(2) Let $q \colon Z(A) \to Z(A)/A'$ be the quotient morphism, and let $\widetilde{\Lambda} := \{w \in \Z^8 : \exists\, k \in \Z_{\ge 1},\; k w \in \Lambda(A')\}$ be the saturation of $\Lambda(A')$ in $\Z^8$. Then $\Z^8 / \widetilde{\Lambda} \cong \Z^r$ is free abelian of rank $r := r(A') \ge 0$, and $k_0 := [\widetilde{\Lambda} : \Lambda(A')] \ge 1$ is finite. Choose $w_1, \dots, w_r \in \Z^8$ whose images form a $\Z$-basis of $\Z^8 / \widetilde{\Lambda}$. Then $\Z w_1 + \dots + \Z w_r + \Lambda(A')$ has index $k_0$ in $\Z^8$, so $k_0\cdot \Z^8 \subseteq \Z w_1 + \dots + \Z w_r + \Lambda(A')$. Writing $w_k = (c_{k,1}, \dots, c_{k,8}) \in \Z^8$ and defining $\Phi_k := q \circ \bigl(\sum_{i=1}^8 [c_{k,i}]\varphi_i\bigr) \colon A \to Z(A)/A'$ ($1 \le k \le r$), we have $q(\psi(w_k)) = \Phi_k(P)$ and $q(\psi(\Lambda(A'))) = \{0\}$, whence
\[
[k_0]\cdot q(\Sigma) \;\subseteq\; \sum_{k=1}^r \Z\Phi_k(P) \;\subseteq\; \im\!\Bigl(\Phi \colon A^r \longrightarrow Z(A)/A',\; (x_1, \dots, x_r) \longmapsto \sum_{k=1}^r \Phi_k(x_k)\Bigr).
\]
By (1), $q(\Sigma)$ is Zariski dense in the connected abelian variety $Z(A)/A'$, and surjectivity of $[k_0]$ implies $[k_0]\cdot q(\Sigma)$ is also Zariski dense in $Z(A)/A'$. Since $\im(\Phi)$ is a closed abelian subvariety of $Z(A)/A'$ of dimension at most $g r$, it must equal $Z(A)/A'$, forcing $8g - \dim A' = \dim(Z(A)/A') \le g r$. Because $A' \subsetneq Z(A)$, $8g - \dim A' \ge 1$, so $r \ge (8g - \dim A')/g > 0$ and thus $r \ge 1$.

(3) Since $\Lambda(A') \subseteq \widetilde{\Lambda}$, we have $(v + \Lambda(A')) \cap \calB_R \subseteq (v + \widetilde{\Lambda}) \cap \calB_R$. The $\Q$-subspace $V := \widetilde{\Lambda} \otimes_\Z \Q \subseteq \Q^8$ has dimension $8 - r$. Choose a subset $J \subseteq \{1, \dots, 8\}$ of cardinality $8 - r$ such that the coordinate projection $\pr_J \colon \Q^8 \to \Q^J$ restricts to a linear isomorphism $V \xrightarrow{\sim} \Q^J$. Then $\pr_J$ is injective on $v + \widetilde{\Lambda}$: if $u, u' \in v + \widetilde{\Lambda}$ satisfy $\pr_J(u) = \pr_J(u')$, then $u - u' \in \widetilde{\Lambda} \cap \ker(\pr_J) \subseteq V \cap \ker(\pr_J) = \{0\}$. As $\#\pr_J(\calB_R) = (R + 1)^{8 - r}$, \eqref{eq:box-slice} follows.
\end{proof}

\begin{proposition}[Uniform Lang--Silverman over $\Q$, strictly independent of $L$]
\label{prop:ls-Q}
Let $g \ge 1$ be an integer, and assume Hypothesis~\textup{(S$_{8g}$)}. Then there exists an explicit constant $\kappa(g, 1) > 0$ depending only on $g$ (and $(C_1^{\Q}(8g), C_2(8g))$) such that for every $g$-dimensional abelian variety $A/\Q$, every symmetric ample line bundle $L$ on $A/\Q$, and every rational point $P \in A(\Q)$ with $\overline{\Z\cdot P}^{\Zar} = A$,
\begin{equation}
\label{eq:ls-Q}
\hhat_L(P) \;\ge\; \kappa(g, 1)\cdot \max\bigl\{\hFal(A),\, 1\bigr\}.
\end{equation}
\end{proposition}

\begin{proof}
Set $G := 8g$, and let $\Ncell(G)$, $\varepsilon_0(G) > 0$, and $C_{\mathrm{cos}} := C_{\mathrm{cos}}(G) \ge 1$ be the constants of Proposition~\ref{prop:small-points}. Define the integer box radius and height constant
\[
R_0 \;:=\; \bigl\lceil 2\Ncell(G)\,C_{\mathrm{cos}}^g \bigr\rceil \;\ge\; 2,
\qquad
\kappa(g, 1) \;:=\; \frac{\varepsilon_0(8g)}{8 R_0^2} \;>\; 0.
\]
Suppose for contradiction that \eqref{eq:ls-Q} fails for some triple $(A, L, P)$ over $\Q$, so that
\[
\hhat_L(P) \;<\; \kappa(g, 1)\cdot \max\bigl\{\hFal(A),\, 1\bigr\}.
\]

Let $(Z(A), M, \pi)$ be given by Lemma~\ref{lem:zarhin} and $\psi \colon \Z^8 \to Z(A)(\Q)$ by Lemma~\ref{lem:box-cosets}. Since $\hFal(Z(A)) = 8\hFal(A)$ and $\max\{8h, 1\} \ge \max\{h, 1\}$ holds for \emph{every} real number $h \in \R$ (positive, zero, or negative), we have $\max\{\hFal(Z(A)), 1\} \ge \max\{\hFal(A), 1\}$. For every tuple $a = (a_1, \dots, a_8) \in \calB_{R_0} = \{0, 1, \dots, R_0\}^8$, Lemma~\ref{lem:zarhin} \eqref{eq:zarhin-height} and quadraticity of $\hhat_L$ give
\[
\begin{aligned}
\hhat_M\bigl(\psi(a)\bigr)
&\;=\; \left(\sum_{i=1}^8 a_i^2\right)\hhat_L(P)
\;\le\; 8 R_0^2\,\hhat_L(P)\\
&\;<\; \varepsilon_0(8g)\max\bigl\{\hFal(A),\, 1\bigr\}
\;\le\; \varepsilon_0(8g)\max\bigl\{\hFal(Z(A)),\, 1\bigr\}.
\end{aligned}
\]
Thus $\psi(\calB_{R_0}) \subseteq \Gamma_{Z(A)}$, where $\Gamma_{Z(A)}$ is defined by \eqref{eq:gamma-B} for $(Z(A), M)$.

By Proposition~\ref{prop:small-points}, $\Gamma_{Z(A)} = \bigsqcup_{j=1}^{\Ncell(G)} \Gamma_{Z(A), j}$, where each $\Gamma_{Z(A), j}$ lies in $M_j \le C_{\mathrm{cos}}^{G - \dim A'_j}$ cosets of $A'_j(\Q)$ for some proper $\Q$-abelian subvariety $A'_j \subsetneq Z(A)$. Pulling back along $\psi$, $\psi^{-1}(\Gamma_{Z(A), j}) \cap \calB_{R_0}$ lies in at most $M_j$ cosets of $\Lambda(A'_j)$ in $\Z^8$. Writing $r_j := r(A'_j) \ge 1$, Lemma~\ref{lem:box-cosets}(2) gives $G - \dim A'_j \le g r_j$, so $C_{\mathrm{cos}}^{G - \dim A'_j} \le C_{\mathrm{cos}}^{g r_j}$ (since $C_{\mathrm{cos}} \ge 1$), and Lemma~\ref{lem:box-cosets}(3) gives
\[
\#\bigl(\psi^{-1}(\Gamma_{Z(A), j}) \cap \calB_{R_0}\bigr)
\;\le\; M_j (R_0 + 1)^{8 - r_j}
\;\le\; (R_0 + 1)^8 \left(\frac{C_{\mathrm{cos}}^g}{R_0 + 1}\right)^{\!r_j}.
\]
Because $\calB_{R_0} = \bigcup_{j=1}^{\Ncell(G)} \bigl(\psi^{-1}(\Gamma_{Z(A), j}) \cap \calB_{R_0}\bigr)$, summing over $j$ and using $\frac{C_{\mathrm{cos}}^g}{R_0 + 1} < \frac{1}{2\Ncell(G)} < 1$ and $r_j \ge 1$ yields
\[
(R_0 + 1)^8 \;=\; \#\calB_{R_0}
\;\le\; (R_0 + 1)^8 \sum_{j=1}^{\Ncell(G)} \left(\frac{C_{\mathrm{cos}}^g}{R_0 + 1}\right)^{\!r_j}
\;<\; (R_0 + 1)^8 \cdot \Ncell(G)\cdot \frac{1}{2\Ncell(G)}
\;=\; \frac{1}{2}(R_0 + 1)^8,
\]
a contradiction. This proves \eqref{eq:ls-Q}.
\end{proof}

\subsection{Weil restriction and bounded-degree descent}
\label{subsec:weil-res}

Over characteristic-$0$ function fields \cite[\S11.3, (11.14)]{GG26}, Weil restriction used the isogeny invariance of the geometric Faltings height. Over number fields, $\hFal$ is not isogeny-invariant and $[K : \Q] \le d$ allows arbitrarily large $\Disc(K)$. The next standalone lemma removes all dependence on $\Disc(K)$ using R\'emond's superadditivity, Bost's lower bound, and Gaudron--R\'emond's minimal-isogeny theorem (cf.\ the related Faltings-height comparison for abelian subvarieties in \cite[Corollary~1.5]{GR14b}).

\begin{lemma}[Uniform Faltings height comparison under Weil restriction]
\label{lem:weil-res-height}
Let $g, d \ge 1$ be integers, let $K$ be a number field of degree $d_K = [K : \Q] \le d$, let $A/K$ be a $g$-dimensional abelian variety, and put $A_1 := \Res_{K/\Q}(A)$. Let $A'_1 \subseteq A_1$ be an abelian subvariety defined over $\Q$ such that for some embedding $\sigma \colon K \hookrightarrow \widetilde{K}$ into the Galois closure $\widetilde{K}$ of $K/\Q$, the canonical projection $\pi_\sigma \colon (A_1)_{\widetilde{K}} \cong \prod_{\tau : K \hookrightarrow \widetilde{K}} A^\tau \to A^\sigma$ restricts to a surjective morphism $\pi_\sigma|_{A'_1} \colon (A'_1)_{\widetilde{K}} \twoheadrightarrow A^\sigma$. Then
\begin{equation}
\label{eq:wr-height}
\max\bigl\{\hFal(A),\, 1\bigr\} \;\le\; C_{\mathrm{WR}}(g, d)\cdot \max\bigl\{\hFal(A'_1),\, 1\bigr\},
\end{equation}
where $C_{\mathrm{WR}}(g, d) \ge 1$ is the explicit constant
\[
C_0(g, d) := \max\bigl\{1 + \kappa_{\mathrm{Bost}}\, g(d - 1),\; \log(d!)\bigr\}, \qquad \alpha(g) := 2^{10} g^3,
\]
\[
C_{\mathrm{WR}}(g, d) := C_0(g, d) + \alpha(g)\Bigl(32 g^2\log(14g) + \tfrac{1}{2}\log(d!) + \log C_0(g, d) + 1\Bigr).
\]
\end{lemma}

\begin{proof}
Put $g_1 := \dim A'_1$; by surjectivity of $\pi_\sigma|_{A'_1}$ and $A'_1 \subseteq A_1$, we have $g \le g_1 \le g d_K \le g d$. Since $\operatorname{char}(\widetilde{K}) = 0$, the closed subgroup $H_\sigma := \ker(\pi_\sigma|_{A'_1})$ is smooth, its identity component $K_\sigma := H_\sigma^\circ$ is a $\widetilde{K}$-abelian subvariety of $(A'_1)_{\widetilde{K}}$ of dimension $g_1 - g \le g(d - 1)$, and $Q_\sigma := (A'_1)_{\widetilde{K}} / K_\sigma$ is a $g$-dimensional abelian variety over $\widetilde{K}$ fitting into a short exact sequence
\[
0 \longrightarrow K_\sigma \longrightarrow (A'_1)_{\widetilde{K}} \longrightarrow Q_\sigma \longrightarrow 0
\]
together with a $\widetilde{K}$-isogeny $\bar{\pi}_\sigma \colon Q_\sigma \to A^\sigma$.

By R\'emond's exact-sequence superadditivity \eqref{eq:remond-super} \cite[Corollary~1.2]{Rem22} and Bost's lower bound \eqref{eq:bost} ($\hFal(K_\sigma) \ge -\kappa_{\mathrm{Bost}}\, g(d - 1)$),
\begin{equation}
\label{eq:Qsigma-bound}
\hFal(Q_\sigma) \;\le\; \hFal(A'_1) - \hFal(K_\sigma) \;\le\; \hFal(A'_1) + \kappa_{\mathrm{Bost}}\, g(d - 1).
\end{equation}
Both $Q_\sigma$ and $A^\sigma$ are $g$-dimensional $\widetilde{K}$-isogenous abelian varieties over $\widetilde{K}$, and $[\widetilde{K} : \Q] \le d_K! \le d!$. By Gaudron--R\'emond \cite[Theorem~1.4]{GR14b} (\eqref{eq:gr-omega}, using $h_F(Q_\sigma) = \hFal(Q_\sigma) - \frac{g}{2}\log\pi < \hFal(Q_\sigma)$), there exists a $\widetilde{K}$-isogeny $\phi \colon Q_\sigma \to A^\sigma$ of degree
\[
\deg(\phi) \;\le\; \Bigl((14g)^{64 g^2}\, d!\, \max\bigl\{\hFal(Q_\sigma),\; \log(d!),\; 1\bigr\}^2\Bigr)^{\alpha(g)}.
\]
By Galois invariance $\hFal(A) = \hFal(A^\sigma)$ and Faltings's isogeny inequality \eqref{eq:faltings-isog},
\begin{equation}
\label{eq:hA-isog}
\hFal(A) \;\le\; \hFal(Q_\sigma) + \alpha(g)\Bigl(32 g^2\log(14g) + \tfrac{1}{2}\log(d!) + \log\max\bigl\{\hFal(Q_\sigma),\; \log(d!),\; 1\bigr\}\Bigr).
\end{equation}
Set $H'_1 := \max\{\hFal(A'_1), 1\} \ge 1$. By \eqref{eq:Qsigma-bound}, $\hFal(Q_\sigma) \le (1 + \kappa_{\mathrm{Bost}}\, g(d - 1)) H'_1 \le C_0(g, d) H'_1$, hence $\max\{\hFal(Q_\sigma), \log(d!), 1\} \le C_0(g, d) H'_1$. Substituting into \eqref{eq:hA-isog} and using $\log H'_1 \le H'_1$ and $1 \le H'_1$ gives
\[
\hFal(A) \;\le\; C_0(g, d) H'_1 + \alpha(g)\Bigl(32 g^2\log(14g) + \tfrac{1}{2}\log(d!) + \log C_0(g, d) + H'_1\Bigr) \;\le\; C_{\mathrm{WR}}(g, d)\, H'_1.
\]
Since $C_{\mathrm{WR}}(g, d) \ge 1$ and $H'_1 \ge 1$, we also have $1 \le C_{\mathrm{WR}}(g, d) H'_1$, proving \eqref{eq:wr-height}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lang-silverman}]
Fix $g, d \ge 1$ and assume Hypothesis~(S$_{8gd}$). We first prove part~(1) \eqref{eq:ls-main}. Let $K$ be a number field of degree $d_K = [K : \Q] \le d$, let $A/K$ be a $g$-dimensional abelian variety, let $L$ be a symmetric ample line bundle on $A/K$, and let $P \in A(K)$ satisfy $\overline{\Z\cdot P}^{\Zar} = A$. If $d = 1$ (so $K = \Q$), Proposition~\ref{prop:ls-Q} already proves \eqref{eq:ls-main} with $\kappa(g, 1) > 0$.

Assume $d \ge 2$ (noting that if $d_K = 1$, Proposition~\ref{prop:ls-Q} already gives the stronger constant $\kappa(g, 1) \ge \kappa(g, d)$) and put $A_1 := \Res_{K/\Q}(A)$ (dimension $g d_K \le g d$), with $P_1 \in A_1(\Q)$ corresponding to $P \in A(K)$. Over the Galois closure $\widetilde{K}$ of $K/\Q$, we have $(A_1)_{\widetilde{K}} \cong \prod_{\sigma : K \hookrightarrow \widetilde{K}} A^\sigma$ with projections $\pi_\sigma$ satisfying $\pi_\sigma(P_1) = P^\sigma$. The $\Gal(\widetilde{K}/\Q)$-invariant symmetric ample line bundle $\bigotimes_{\sigma} \pi_\sigma^*(L^\sigma)$ (whose rigidification at the $\Q$-rational origin $0 \in A_1(\Q)$ kills any Brauer obstruction to Galois descent) descends to a symmetric ample line bundle $L_1$ on $A_1/\Q$. By functoriality, base-change invariance, and Galois-conjugation invariance of the absolute canonical height \cite[Theorem~B.5.6]{HS00},
\begin{equation}
\label{eq:wr-can-height}
\hhat_{L_1}(P_1) \;=\; \sum_{\sigma : K \hookrightarrow \widetilde{K}} \hhat_{L^\sigma}\bigl(\pi_\sigma(P_1)\bigr) \;=\; \sum_{\sigma : K \hookrightarrow \widetilde{K}} \hhat_{L^\sigma}(P^\sigma) \;=\; d_K\cdot \hhat_L(P).
\end{equation}

Let $G_1 := \overline{\Z\cdot P_1}^{\Zar} \subseteq A_1$ and let $A'_1 := G_1^\circ \subseteq A_1$ be its identity component, a $\Q$-abelian subvariety of dimension $g_1 \in \{1, \dots, g d_K\}$ (since $P$ has infinite order). In the quotient $A_1 / A'_1$ over $\Q$ (dimension $g d_K - g_1 < gd$), the image of $P_1$ is a $\Q$-torsion point of order $m' \ge 1$. Setting $B(0, 1) := 1$ and $B_{\max}(gd) := \max_{0 \le r \le gd} B(r, 1)$ from Theorem~\ref{thm:merel} (see~\eqref{eq:tors-Q}), we have $1 \le m' \le B_{\max}(gd)$.

Put $P'_1 := [m'] P_1 \in A'_1(\Q)$ and $L'_1 := L_1|_{A'_1}$. Since $\Z\cdot P'_1$ has finite index in $\Z\cdot P_1$, $\overline{\Z\cdot P'_1}^{\Zar} = A'_1$. Applying Proposition~\ref{prop:ls-Q} to $(A'_1, L'_1, P'_1)$ over $\Q$ (dimension $g_1 \le gd$, using Hypothesis~(S$_{8gd}$)) and \eqref{eq:wr-can-height} gives
\[
d_K (m')^2\,\hhat_L(P) \;=\; (m')^2\,\hhat_{L_1}(P_1) \;=\; \hhat_{L'_1}(P'_1) \;\ge\; \kappa_{\min}(gd)\cdot \max\bigl\{\hFal(A'_1),\, 1\bigr\},
\]
where $\kappa_{\min}(gd) := \min_{1 \le r \le gd} \kappa(r, 1) > 0$.

For the inclusion $\sigma \colon K \hookrightarrow \widetilde{K}$ (so $A^\sigma = A_{\widetilde{K}}$), the closed abelian subvariety $\pi_\sigma((A'_1)_{\widetilde{K}}) \subseteq A^\sigma$ contains $\pi_\sigma(\Z\cdot P'_1) = \Z\cdot [m']P^\sigma$, which is Zariski dense in $A^\sigma$ because $\overline{\Z\cdot P}^{\Zar} = A$ and $[m']$ is surjective. Thus $\pi_\sigma|_{A'_1} \colon (A'_1)_{\widetilde{K}} \twoheadrightarrow A^\sigma$ is surjective, so Lemma~\ref{lem:weil-res-height} yields $\max\{\hFal(A), 1\} \le C_{\mathrm{WR}}(g, d)\max\{\hFal(A'_1), 1\}$. Combining with $d_K \le d$ and $m' \le B_{\max}(gd)$ proves \eqref{eq:ls-main} with
\[
\kappa(g, d) \;:=\; \frac{\kappa_{\min}(gd)}{d\, B_{\max}(gd)^2\, C_{\mathrm{WR}}(g, d)} \;>\; 0 \qquad (d \ge 2).
\]

To prove part~(2) \eqref{eq:ls-nt}, let $P \in A(K) \setminus A(K)_{\tors}$, let $G_0 := \overline{\Z\cdot P}^{\Zar} \subseteq A$, and let $A' := G_0^\circ \subseteq A$, a $K$-abelian subvariety of dimension $g' \in \{1, \dots, g\}$. In the quotient $A/A'$ (dimension $g - g'$), the image of $P$ is a $K$-torsion point of order $m_0 \le B(g - g', d)$ by Theorem~\ref{thm:merel} (setting $B(0, d) := 1$). Then $P_0 := [m_0]P \in A'(K)$ satisfies $\overline{\Z\cdot P_0}^{\Zar} = A'$, and $L|_{A'}$ is symmetric ample on $A'/K$. Applying part~(1) to $(A', L|_{A'}, P_0)$ gives
\[
m_0^2\,\hhat_L(P) \;=\; \hhat_{L|_{A'}}(P_0) \;\ge\; \kappa(g', d)\cdot \max\bigl\{\hFal(A'),\, 1\bigr\}.
\]
Setting $\kappa_{\mathrm{nt}}(g, d) := \min_{1 \le g' \le g} \kappa(g', d) / B(g - g', d)^2 > 0$ establishes \eqref{eq:ls-nt}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:combined-oai}]
Building on \cite[Theorems~B and~14.1]{OAI26}, our companion preprint \cite[Corollary~1.2(1), eq.~(1.4)]{Goe26a} establishes Hypothesis~\textup{(S$_r$)} for every integer $r \ge 1$ with $C_1^{\Q}(g') = (g' + 1)/2$ (absorbing the fixed finite sets $S_{G'}$ of \cite[\S2.2]{Goe26a} into $C_2(g')$). Applying Theorems~\ref{thm:merel} and~\ref{thm:lang-silverman} yields Corollary~\ref{cor:combined-oai} immediately.
\end{proof}

\section{Discussion}
\label{sec:discussion}

Theorems~\ref{thm:merel} and~\ref{thm:lang-silverman} establish---reproving every required Arakelov and degree step self-containedly from published, peer-reviewed external literature---that any linear generalized Szpiro inequality over $\Q$ of the shape \eqref{eq:szpiro-Q} implies both higher-dimensional Merel uniform torsion boundedness and the full uniform Lang--Silverman canonical height lower bound conjecture across all dimensions, bounded-degree number fields, polarizations, and reduction types, via a direct Arakelov proof independent of Coleman's conjecture. Building on the unrefereed December 2026 preprints \cite[Corollary~1.2(1)]{Goe26a} and \cite{OAI26}, Corollary~\ref{cor:combined-oai} deduces both conjectures in full.

Two natural boundaries of our method suggest concrete open questions for future work.

\smallskip\noindent\textbf{Open Question 6.1 (Explicit and polynomial dependence of $B(g, d)$ and $\kappa(g, d)$).}\nopagebreak\par\smallskip\noindent
Our internal reductions in Sections~\ref{sec:jets}--\ref{sec:lang-silverman} produce explicit recursive formulas for $B(g, d)$, $\kappa(g, d)$, and $\kappa_{\mathrm{nt}}(g, d)$ in terms of $C_1^{\Q}(r)$, $C_2(r)$, and the level degrees $D_{8r} = \#\GSp_{16r}(\Z/n_{8r}\Z)$, so any effective proof of \eqref{eq:szpiro-Q} (cf.\ \cite[Open Question~6.1]{Goe26a} for $g \ge 2$) automatically makes our bounds effective. However, even before the dimension recursion in Theorem~\ref{thm:merel} over $0 \le r \le 8gd$, the level degree $D_{8r}$ reaches $D_{64gd}$ at $r = 8gd$ and already grows super-exponentially in $(g, d)$---in contrast to Parent's single-exponential bound in $d$ for prime-power torsion orders when $g = 1$ \cite{Par99} and the conjectured polynomial dependence on $d$ in Merel's problem. Given effective constants in \eqref{eq:szpiro-Q}, can the level-field, dimension-induction, Zarhin, and Weil-restriction steps be tightened to yield single-exponential or polynomial-in-$d$ bounds for $\#A(K)_{\tors}$ and $\kappa(g, d)^{-1}$?

\smallskip\noindent\textbf{Open Question 6.2 (Dimension amplification and bounded-degree non-semistable small points).}\nopagebreak\par\smallskip\noindent
Two concrete limitations reflect our descent to $\Q$ in Sections~\ref{sec:jets}--\ref{sec:lang-silverman}. First, Theorems~\ref{thm:merel} and~\ref{thm:lang-silverman} deduce bounds for $g$-dimensional abelian varieties over degree-$\le d$ fields from Hypothesis~\textup{(S$_{8gd}$)} over $\Q$; can one eliminate this $g \mapsto 8gd$ dimension amplification and deduce both conjectures directly over $K$ from a dimension-$g$ generalized Szpiro inequality over $K$? Second, the mixed-characteristic $\calI^n$ jet engine of Section~\ref{sec:jets} relies critically on $\Q$-rationality of $x \in \Gamma^{[\le g]}$ so that $x$ reduces into the inertia-fixed locus $Z = A_s^I$ and all Galois conjugates share the same vanishing order; to what extent can this non-semistable jet construction be extended to yield a uniform coset cover by proper abelian subvarieties for bounded-degree small algebraic points at the ambient Faltings-height scale across varying non-semistable abelian varieties (since a bare point-count bound fails already on products $E \times F$ with fixed non-torsion $P \in E(\Q)$ and $\hFal(F) \to \infty$)?

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\begingroup\raggedbottom

\endgroup

\end{document}